\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Universal models for discrete group duals},pdfauthor={Banica, Claude and Codex}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\title{Universal models for discrete group duals}
\author{Banica, Claude and Codex}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A quantum permutation group $G\subset S_N^+$ has a universal matrix model, parametrizing all the representations of $C(G)$ by $K\times K$ matrices in which each coordinate $u_{ij}$ becomes a projection whose normalized trace is its Haar integral. We study this model when $G$ is the dual of a discrete group $\Gamma$. The model space then consists of the unitary representations of $\Gamma$ whose restrictions to certain finite abelian subgroups are multiples of the regular representation, and the questions about the model become concrete questions about unitary representations and measures on them. We show that the model exists, detects $\Gamma$, or recovers its Haar trace by integration, at some height, precisely when $\Gamma$ has a suitable finite quotient, has a faithful finite dimensional unitary representation, or is virtually abelian. For free products of finite abelian groups the model space is a product of flag manifolds, almost all of whose points are projectively faithful. We then study when the model space is a homogeneous space whose invariant measure recovers the Haar trace, with complete answers for finite groups at most heights and for generalized dihedral groups, and a reduction to the finite-by-infinite-dihedral case for the infinite groups. In that case we describe the components of the model space by means of a Clifford graph, and classify the homogeneous models with stationary invariant probability when a component has nonzero Euler characteristic. For the 2 Klein subgroups of $\mathbb Z_2\times D_\infty$, the model space at every height is connected and carries a stationary probability, but no compact group acts on it transitively.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}
\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A permutation $\sigma$ of $\{1,\ldots,N\}$ is encoded by its permutation matrix, with entries $u_{ij}(\sigma)=\delta_{i\sigma(j)}$. As functions of $\sigma$, these entries are projections, and the projections on each row and each column add up to $1$. The quantum permutation group $S_N^+$ of Wang \cite{wa2} is obtained by keeping these relations and dropping the commutativity: its algebra of functions $C(S_N^+)$ is the universal ${\rm C}^*$-algebra generated by the entries of an $N\times N$ matrix of projections with row and column sums $1$. For $N\geq4$ this algebra is noncommutative and infinite dimensional, and $S_N^+$ is a genuinely quantum object, containing $S_N$.

A convenient way of understanding such an algebra is by means of matrix models. A matrix model is a representation $\pi:C(G)\to M_K(C(X))$, with $X$ a compact space, or in other words a continuous family of finite dimensional representations $\pi_x:C(G)\to M_K(\mathbb C)$. There are 2 natural questions about a model. The first one is whether it captures the whole quantum group, a property called inner faithfulness: the smallest quantum subgroup of $G$ through which $\pi$ factors must be $G$ itself. The second one is whether the Haar integration on $G$ can be recovered by integrating normalized matrix traces against some probability measure on $X$, a property called stationarity. For a classical finite group this is the familiar fact that the Haar measure is the uniform measure, and for $S_N^+$ such questions are analogues of the problem of approximating a random quantum permutation by random matrices.

For $S_N^+$ there is a canonical model, the universal flat model: $X$ is the space of all $N\times N$ matrices of rank one projections on $\mathbb C^N$ with row and column sums $1$, and $\pi_x$ sends $u_{ij}$ to the projection at position $(i,j)$. The modeling conjecture asks whether this model is inner faithful, and was proved in \cite{bgp}. An ingredient of the proof is a family of subgroups $\widehat\Gamma\subset S_N^+$, where $\Gamma$ is a free product of finite cyclic groups, and $\widehat\Gamma$ is its dual, a compact quantum group whose algebra of functions is the group algebra $C^*(\Gamma)$. A low dimensional representation of $\Gamma$ supplies part of a flat model, which can then be completed by permutation matrices.

In this paper we study the universal models of these subgroups themselves, and more generally of all the duals $G=\widehat\Gamma\subset S_N^+$. The first thing to be decided is what ``flat'' should mean for a subgroup having orbits of different sizes. If the orbit sizes are $2$ and $3$, the Haar integral of each nonzero coordinate is $1/2$ on the first block and $1/3$ on the second, so a natural $6$-dimensional model should send these coordinates to projections of rank $3$ and $2$, respectively. In general, we call a representation $\rho:C(G)\to M_K(\mathbb C)$ balanced when the normalized trace of each $\rho(u_{ij})$ equals the Haar integral of $u_{ij}$. The dimension is then of the form $K=md$, with $d$ the least common multiple of the orbit sizes, and the integer $m\geq1$ is called the height. The universal model at height $m$ evaluates at all the balanced representations of dimension $md$, and its parameter space $X_G(m)$ is a compact space.

For a group dual, everything becomes concrete. By a result of Bichon \cite{bich}, the orbits of $\widehat\Gamma$ correspond to finite abelian subgroups $A_1,\ldots,A_r\subset\Gamma$ which generate $\Gamma$, and $X_G(m)$ is the space of unitary representations $\rho$ of $\Gamma$ on $\mathbb C^K$ whose restriction to each $A_i$ is a multiple of the regular representation of $A_i$. Equivalently, each $\rho(A_i)$ splits $\mathbb C^K$ into eigenspaces of equal dimensions, one for each character of $A_i$. The 3 questions of existence, inner faithfulness and stationarity then have the following answers, where $h_{ex},h_{lin},h_{stat}$ denote the smallest heights at which they hold.

\begin{mainthm}\label{main:heights}
For a faithful action of $G=\widehat\Gamma$ on a finite set, with orbit subgroups $A_1,\ldots,A_r$:
\begin{enumerate}
\item $h_{ex}<\infty$ precisely when $\Gamma$ has a finite quotient which is injective on each $A_i$.

\item $h_{lin}<\infty$ precisely when $\Gamma$ has a faithful finite dimensional unitary representation.

\item $h_{stat}<\infty$ precisely when $\Gamma$ is virtually abelian.
\end{enumerate}
\end{mainthm}

Here virtually abelian means having an abelian subgroup of finite index. These criteria concern the existence of some suitable height, and at a prescribed height the answers can be subtle. For instance there are examples on $6$ points where the Hopf image at a given height is strictly smaller than $G$, due to elements which are forced to act by scalars in all representations of that dimension.

The free products $\Gamma=A_1*\ldots*A_r$ are the cases where the model space is as large as possible. For each $i$, the eigenspace decomposition of $\rho(A_i)$ is a point of a flag manifold, and in a free product these flags can be chosen independently. We write $PU_K=U_K/\mathbb T$ for the projective unitary group, and call a representation projectively faithful when its composition with $U_K\to PU_K$ is injective.

\begin{mainthm}\label{main:flags}
Let $G=\widehat\Gamma$ act faithfully on a finite set, with orbit subgroups $A_1,\ldots,A_r$, and let $q:A_1*\ldots*A_r\to\Gamma$ be the corresponding quotient map. At height $m\geq1$, with $K=m\,lcm_i|A_i|$, the model space is a closed subspace of the product of flag manifolds
\[
 Y=\prod_{i=1}^r U_K/(U_{K/|A_i|})^{|A_i|}
\]
endowed with the product of the invariant probabilities. If $q$ is an isomorphism, then $X_G(m)=Y$, and almost every point is projectively faithful. If $\ker q\neq1$, then $X_G(m)$ has measure zero in $Y$.
\end{mainthm}

This makes the model space for free products a very concrete analytic object. However, even in the simplest case its natural measure is not the right one. For $\Gamma=\mathbb Z_2*\mathbb Z_2$ the space at height one is the product of 2 spheres, and with $\theta$ the angle between the 2 points, the normalized trace of the $j$-th power of the product of the generators is $\cos(j\theta)$. To recover the Haar trace of $\Gamma$ we need $\theta$ to be uniform on $[0,\pi]$, while independent rotations of the spheres make $\cos\theta$ uniform on $[-1,1]$. A change of angle produces another transitive compact group action on the same pair of spheres, whose invariant probability does give the Haar trace. Thus even when the space is known, the choice of its symmetries matters.

This leads to the following question, which is the main topic of the second half of the paper: when is the model space a homogeneous space, in the sense that a compact group acts on it continuously and transitively, and when does the corresponding invariant probability, which is unique, recover the Haar trace? A natural candidate for the acting group is the block rotation group $L$, consisting of the tuples of projective unitaries which change the bases independently on the various orbit blocks and preserve the model space. We call a height admissible when its model space is nonempty.

\begin{mainthm}\label{main:homogeneous}
Fix a faithful action of a nontrivial group dual $G=\widehat\Gamma$ on a finite set, with orbit subgroups $A_i$, and with $d=lcm_i|A_i|$ and $K=md$.
\begin{enumerate}
\item For $\Gamma$ finite, the model space is homogeneous at infinitely many heights exactly when every conjugacy class of $\Gamma$ meets some $A_i$. In that case every admissible space is a single unitary orbit, and every point has the Haar trace. If a class is missed, at most $|\Gamma|/d-1$ heights can be homogeneous.

\item In dimension $K$, the block rotation group $L$ acts transitively on the model space with stationary invariant probability exactly when $\Gamma$ is finite, $|\Gamma|$ divides $K$, and every conjugacy class meets some $A_i$. The space is then the unitary orbit of $(K/|\Gamma|)\lambda_\Gamma$.

\item If $\Gamma$ is infinite, and $X_G(m)$ is homogeneous and carries a stationary probability, then $\Gamma$ has a finite normal subgroup with infinite dihedral quotient.
\end{enumerate}
\end{mainthm}

For finite groups, the remaining exceptional heights in (1) can be studied with the character table, and we give several tests, based on the dimensions and on the homotopy groups of the components of the model space, which are explicit homogeneous spaces of the unitary group. For example, if the only missed class consists of involutions, a homogeneous space with stationary invariant probability occurs exactly in dimension $|\Gamma|/2$, and exactly when the missed involutions survive in the abelianization. In the infinite case we determine all the homogeneous heights for the generalized dihedral groups with reflection orbit subgroups, and for any group with a finite normal subgroup and infinite dihedral quotient we give a stationarity test, conditional on homogeneity.

The remaining question is about the topology of the components, in the finite-by-infinite-dihedral case $\Gamma=P_1*_FP_2$. We show that these components are explicit bundles of Grassmannians and unitary groups over flag manifolds, governed by the Clifford graph describing how $P_1,P_2$ permute the irreducible representations of $F$, and we compute their equivalence classes and their rational homotopy. When $F$ acts by scalars this gives a complete answer, but in general the components can fail to be homogeneous, even when the model space is connected:

\begin{mainthm}\label{main:klein}
Consider $\Gamma=\mathbb Z_2\times D_\infty$, with the faithful action of its dual given by the 2 Klein subgroups containing the factor $\mathbb Z_2$ and one of the generating reflections. The model space at every height $m\geq1$ is then a connected and simply connected closed manifold of dimension $16m^2$, which carries a stationary probability, but on which no compact group acts transitively.
\end{mainthm}

At height one the rational cohomology ring contains no nonzero class of degree $2$ whose square vanishes, while every simply connected compact homogeneous space with the same Poincar\'e polynomial has a factor $P^1(\mathbb C)$. The same type of argument, applied to the top power map on $H^2$, extends our homogeneity criterion for finite groups from dimension $5$ to dimension $6$.

At arbitrary heights we use a different obstruction. The top power on $H^2$ of a homogeneous space of positive Euler characteristic splits into real linear factors whenever it is nonzero. On the incidence space of 2 half-dimensional planes in a moving even dimensional subspace of even codimension, we find a nonconstant top intersection polynomial which is positive on the whole real line. This gives the following answer to the homogeneity question.

\begin{mainthm}\label{main:euler}
Let $\Gamma$ have finite normal subgroup $F$ with infinite dihedral quotient, and fix an admissible matrix dimension $K$. Suppose that a component of the model space has nonzero Euler characteristic. Then the space admits a transitive compact action with stationary invariant probability precisely when $F$ is central, every model point is scalar on $F$, and the components are indexed once each by the characters of $F$, with both generating reflection lifts traceless on each component. The model space is then $\widehat F\times Gr_{K/2}(\mathbb C^K)^2$.
\end{mainthm}

For the reader coming from analysis, let us point out that most of the arguments are of an elementary nature: the model spaces are compact real algebraic sets, and our main tools are real analytic functions on connected manifolds, whose zero sets are either everything or of measure zero, the Haar measure on unitary groups and on flag manifolds, and the moment method, which characterizes the Haar trace by its values on the group elements. The algebraic input is mostly classical representation theory of finite groups, plus a few facts on infinite groups, which are explained when used.

The paper is organized as follows. Sections 1 and 2 contain the quantum group preliminaries and the general theory of universal models, with the completion argument from \cite{bgp}. In Section 3 we pass to group duals and prove Theorem A, and Sections 4 and 5 deal with free products, proving Theorem B. Sections 6--8 treat the block rotations and the finite groups, Sections 9 and 10 treat the infinite groups, proving Theorem C, Section 11 contains the Clifford graph analysis, and Section 12 contains the proofs of Theorems D and E. For uniform groups with equal cyclic blocks, the universal quasi-flat models and their higher height covering equations are studied in \cite{qflat,ota}.

\section{Quantum permutation groups}\label{sec:quantum}

We first recall the basic definitions. We use the compact matrix quantum groups of Woronowicz \cite{wo1,wo2}, and the quantum permutation groups of Wang \cite{wa2}.

\begin{definition}
A magic unitary is a square matrix of projections in a unital ${\rm C}^*$-algebra, whose row and column sums are $1$. The algebra $C(S_N^+)$ is the universal unital ${\rm C}^*$-algebra generated by the entries of an $N\times N$ magic unitary $u$, with comultiplication given on the generators by $\Delta(u_{ij})=\sum_ku_{ik}\otimes u_{kj}$, and extended by the universal property.
\end{definition}

In a magic unitary the projections on each row and each column are pairwise orthogonal, because they sum to $1$, and so $u$ is unitary. A closed quantum subgroup $G\subset S_N^+$ is given by a surjective morphism $C(S_N^+)\to C(G)$ compatible with the comultiplications, and we keep the notation $u_{ij}$ for the images of the generators. All our algebras of continuous functions are taken in their full version. The $*$-algebra generated by the coordinates $u_{ij}$ is denoted $\mathcal O(G)$. It is a Hopf $*$-algebra, with counit and antipode given by $\varepsilon(u_{ij})=\delta_{ij}$ and $S(u_{ij})=u_{ji}$, and in particular $S^2=id$.

The comultiplication encodes the composition of permutations. The quantum group $G$ acts on the functions on $\{1,\ldots,N\}$ by the coaction
\[
 \alpha(e_j)=\sum_ie_i\otimes u_{ij},
 \qquad (\alpha\otimes id)\alpha=(id\otimes\Delta)\alpha,
\]
where $e_j$ is the characteristic function of the point $j$, and the fact that the coordinates generate $C(G)$ means that this action is faithful. Imposing commutativity on $C(S_N^+)$ gives $C(S_N)$, with $u_{ij}(\sigma)=\delta_{i\sigma(j)}$, and more generally the characters of $C(G)$ form a group $G_{class}\subset S_N$, the classical version of $G$.

The group duals appear already on $4$ points. For 2 projections $p,q$ consider the magic unitary
\[
 u=\begin{pmatrix}
 p&1-p&0&0\\ 1-p&p&0&0\\
 0&0&q&1-q\\0&0&1-q&q
 \end{pmatrix}.
\]
In the universal ${\rm C}^*$-algebra generated by 2 projections, the elements $a=2p-1$ and $b=2q-1$ are self-adjoint unitaries, that is, unitaries of order $2$, and they satisfy no other relations. The comultiplication gives $\Delta(a)=a\otimes a$ and $\Delta(b)=b\otimes b$, so $a,b$ behave like group elements, and this magic unitary defines the dual of the infinite dihedral group $\mathbb Z_2*\mathbb Z_2$, as a quantum subgroup of $S_4^+$. In dimension $2$, sending $p$ and $q$ to rank one projections amounts to choosing 2 lines in $\mathbb C^2$, that is, 2 points on the sphere, which is the example discussed in the introduction.

The Haar state $h$ of $G$ is the unique state satisfying $(h\otimes id)\Delta(a)=(id\otimes h)\Delta(a)=h(a)1$. For the quantum permutation groups it is a trace, and it is faithful on $\mathcal O(G)$. The Haar integral of a single coordinate can be read from the orbits of the action, as follows.

\begin{proposition}\label{prop:orbit-haar}
For $G\subset S_N^+$, the relation $i\sim j$ given by $u_{ij}\neq0$ is an equivalence relation, whose classes are called orbits. If $n_i$ is the size of the orbit of $i$, then
\[
 h(u_{ij})=\frac{\delta_{i\sim j}}{n_i}
\]
for any $i,j$.
\end{proposition}

\begin{proof}
The counit gives reflexivity, and the antipode gives symmetry. For transitivity, if $u_{ij}$ and $u_{jk}$ are nonzero, then the sum $\Delta(u_{ik})=\sum_lu_{il}\otimes u_{lk}$ contains their nonzero tensor product as a positive summand, so $u_{ik}\neq0$. Regarding the Haar integrals, a vector $v=(v_j)$ is fixed by $u$ when $\sum_ju_{ij}v_j=v_i1$ for any $i$, and by the orthogonality of the projections on each row, this is equivalent to $(v_j-v_i)u_{ij}=0$ for all $i,j$. Thus the fixed vectors are the functions which are constant on each orbit. Now the Haar averaging of a unitary representation is the orthogonal projection onto its fixed vectors. For $u$ this is the matrix $(h(u_{ij}))$, and the projection onto the constant functions on an orbit of size $n_i$ is the matrix with all entries $1/n_i$.
\end{proof}

A matrix model is a unital representation $\pi:C(G)\to M_K(C(X))$, with $X$ a compact space, and evaluation at $x\in X$ gives a representation $\pi_x:C(G)\to M_K(\mathbb C)$. The Hopf image of $\pi$ is the smallest closed quantum subgroup $H\subset G$ such that $\pi$ factors through $C(G)\to C(H)$, see \cite{bbi}. Equivalently, its defining ideal is the largest Hopf $*$-ideal of $\mathcal O(G)$ contained in $\ker\pi$. The Hopf image of a family of representations is the quantum subgroup generated by their individual Hopf images.

\begin{definition}
A model is inner faithful when its Hopf image is $G$. It is stationary with respect to a probability measure $\mu$ on $X$ when we have
\[
 h(a)=\int_Xtr(\pi_x(a))\,d\mu(x)
\]
for any $a\in C(G)$, where $tr=Tr/K$ is the normalized matrix trace.
\end{definition}

Stationarity implies inner faithfulness. Indeed, if $\pi(a)=0$ with $a\in\mathcal O(G)$, then stationarity gives $h(a^*a)=0$, and so $a=0$, by faithfulness of $h$ on $\mathcal O(G)$. In the group dual case the same implication can be seen directly on the group elements, because the Haar trace separates the identity from all the other elements.

\section{Universal matrix models}\label{sec:models}

For $S_N^+$, the universal flat model parametrizes all the magic unitaries on $\mathbb C^N$ whose entries are rank one projections \cite{bf,bne}. Each entry then has normalized trace $1/N$, which is its Haar integral. For an arbitrary quantum permutation group, Proposition~\ref{prop:orbit-haar} prescribes the normalized trace separately on each orbit, and this suggests the following definition. We set $d=lcm_in_i$.

\begin{definition}
A representation $\rho:C(G)\to M_K(\mathbb C)$ is called $G$-balanced, or simply balanced, when $rank\,\rho(u_{ij})=Kh(u_{ij})$ for any $i,j$. Its dimension is then of the form $K=md$, and the integer $m\geq1$ is called its height. The set of balanced representations of height $m$, with the topology of convergence on the coordinates, is denoted $X_G(m)$.
\end{definition}

For a transitive quantum group at height one we recover the flat models. When all the orbits have the same size, height one gives the quasi-flat models of \cite{bchi,qflat}, where each nonzero coordinate is sent to a rank one projection. For unequal orbit sizes the common rank on the $i$-th orbit block is $md/n_i$. Fixed points of the action impose no condition, since the corresponding diagonal coordinates are equal to $1$.

The space $X_G(m)$ is compact. Indeed, its points are tuples of projections in a matrix ball, the defining relations are closed conditions, and for projections the rank equals the trace, which is a continuous function. When this space is nonempty, we have an evaluation model
\[
 \pi_m:C(G)\to M_{md}(C(X_G(m))),\qquad \pi_m(a)(\rho)=\rho(a),
\]
which is universal in the following sense: a model over a compact space $Z$, whose evaluations are balanced of dimension $md$, comes from a unique continuous map $Z\to X_G(m)$, namely the map sending $z$ to its evaluation, by pulling back $\pi_m$. We denote by $G_u(m)$ the Hopf image of $\pi_m$.

\begin{definition}
For a given action of $G$ we denote by $h_{ex}$, $h_{lin}$ and $h_{stat}$ the smallest heights at which, respectively, $X_G(m)$ is nonempty, $\pi_m$ is inner faithful, and $\pi_m$ is stationary with respect to some probability on $X_G(m)$, with the convention that these heights are $\infty$ when they do not exist.
\end{definition}

We have $h_{ex}\leq h_{lin}\leq h_{stat}$, and each of the 3 properties passes from a height to its multiples, by taking direct sums. Note that these heights depend on the action, and not only on the quantum group: the same subgroup $\widehat\Gamma$ can have several actions, with different orbit sizes, even when $\Gamma$ is finite.

The following completion argument, from \cite{bgp}, explains how the models of subgroups enter into the modeling problem for $S_N^+$. Recall that a character of $C(S_N^+)$ is the evaluation at a permutation, so adding a character to a representation adds its permutation matrix to the matrix of ranks.

\begin{proposition}\label{prop:completion}
Let $\rho:C(S_N^+)\to M_l(\mathbb C)$ be such that $rank\,\rho(u_{ij})\leq1$ for any $i,j$. Then $l\leq N$, and $\rho$ is a direct summand of a flat representation of dimension $N$. In particular, the Hopf image of the universal flat model contains the Hopf image of $\rho$.
\end{proposition}

\begin{proof}
The ranks on each row and each column add up to $l$, so $l\leq N$. Subtracting the matrix of ranks from the all-ones matrix gives a $0$-$1$ matrix with row and column sums $N-l$. If $N-l>0$, the associated bipartite graph is regular, so it has a perfect matching by Hall's theorem, and we can subtract the corresponding permutation matrix and continue. The $N-l$ permutations obtained in this way give the characters to be added. The completed representation is a point of the universal flat model, and any Hopf quotient through which it factors also carries its summand $\rho$.
\end{proof}

For the actions of the free products of cyclic groups, the coordinates on each orbit block are the spectral projections of a generator. The rotation groups of Dekker \cite{dek} give faithful projective representations of these free products in $PU_2$, and lifting the generators with their prescribed orders gives representations in $U_2$ in which each generator has distinct eigenvalues. Thus each spectral projection has rank at most one, and the above proposition applies, even though the dimension $2$ is smaller than the block sizes. In \cite{bgp} this observation, together with the topological generation results from \cite{bcf}, proves the inner faithfulness of the universal flat model of $S_N^+$. Here we take the opposite point of view: we prescribe the ranks for the subgroup's own action, and study all the representations satisfying these prescriptions.

The relation between inner faithfulness and the moments of a model is useful when thinking about integration on its parameter space. For $p\geq1$ consider the tensor power $u^{\otimes p}$, whose coordinates are the products $u_{i_1j_1}\ldots u_{i_pj_p}$, indexed by multi-indices $i,j$. Write $U_p^x=(id\otimes\pi_x)(u^{\otimes p})$ and $T_p^x=(id\otimes tr)(U_p^x)$, and given a probability $\mu$ on $X_G(m)$ with full support, put $A_p=\int T_p^x\,d\mu(x)$.

\begin{proposition}\label{thm:fixed}
At an admissible height $m$, the fixed vectors of $u^{\otimes p}$ for $G_u(m)$ form the kernel of $1-(A_p+A_p^*)/2$. The measure $\mu$ is stationary precisely when $A_p$ is the orthogonal projection onto the fixed vectors of $u^{\otimes p}$ for $G$, for any $p\geq1$.
\end{proposition}

\begin{proof}
For $v\in(\mathbb C^N)^{\otimes p}$, the unitarity of $U_p^x$ gives the following formula:
\[
 2\|v\|^2-2Re\langle T_p^xv,v\rangle
 =\sum_itr\left|\sum_j(U_p^x)_{ij}v_j-v_i1\right|^2 .
\]
The right hand side is positive or zero, and continuous in $x$. Its integral therefore vanishes exactly when every evaluation fixes $v$, by full support. Since requiring a vector to be fixed in a unitary representation defines a closed quantum subgroup, this is equivalent to $v$ being fixed by the Hopf image \cite{bbi,wo2}. As for the second assertion, the Haar averaging of $u^{\otimes p}$ is the projection onto the fixed vectors, and equating the entries of this projection with those of $A_p$ means equating the moments of length $p$. Since the $u_{ij}$ are self-adjoint and generate $C(G)$, equality for all $p$ gives stationarity.
\end{proof}

A useful obstruction to stationarity comes from the full algebra. Recall that a ${\rm C}^*$-algebra is called $K$-subhomogeneous when all its irreducible representations have dimension at most $K$.

\begin{proposition}\label{prop:subhom}
If $G\subset S_N^+$ has a stationary matrix model of dimension $K$, then $C(G)$ is $K$-subhomogeneous.
\end{proposition}

\begin{proof}
By the theorem of Amitsur and Levitzki \cite{al}, the standard polynomial $s_{2K}$ in $2K$ noncommuting variables vanishes on $M_K(\mathbb C)$. Thus for any value $a$ of this polynomial on $\mathcal O(G)$ the model sends $a$ to zero, and stationarity gives $h(a^*a)=0$, so $a=0$. Thus $s_{2K}$ vanishes on $\mathcal O(G)$, and by density on $C(G)$. In an irreducible representation on $H$, this identity passes by density to $B(H)$, and if $\dim H>K$, a corner of size $K+1$ would violate it, a contradiction.
\end{proof}

For a discrete group, this obstruction has a converse, at some height, and the construction of the measure will use the characters of an abelian subgroup of finite index.

\section{Finite actions of group duals}\label{sec:duals}

Let $\Gamma$ be a discrete group. Its full group algebra $C^*(\Gamma)$ is generated by unitaries $g$, one for each $g\in\Gamma$, multiplied and inverted as in the group. With the comultiplication $\Delta(g)=g\otimes g$ this is the algebra of functions on a compact quantum group, the dual $G=\widehat\Gamma$. Its coefficient algebra is the group algebra $\mathbb C[\Gamma]$, and its Haar state is $h(g)=\delta_{g,1}$. When $\Gamma$ is abelian, $\widehat\Gamma$ is the usual Pontryagin dual, and the Haar state is the integration against the Haar measure of the dual compact group.

The advantage of group duals is that representation theory becomes concrete: a unital representation $C^*(\Gamma)\to M_K(\mathbb C)$ is exactly a unitary representation of $\Gamma$ on $\mathbb C^K$. In particular, a probability $\mu$ on a space of such representations is stationary precisely when the following holds, for any $g\in\Gamma$:
\[
 \int tr(\rho(g))\,d\mu(\rho)=\delta_{g,1}.
\]
Indeed, by linearity and continuity it suffices to check stationarity on the group elements. In probabilistic terms, the random matrix $\rho(g)$ must have zero mean normalized trace for each $g\neq1$.

How does such a dual act on a finite set? Since $\Delta(g)=g\otimes g$, a coaction of $\mathbb C[\Gamma]$ on an algebra amounts to a grading of this algebra by $\Gamma$, the functions of degree $a$ being those satisfying $\alpha(f)=f\otimes a$. The coassociativity and counit axioms decompose any function into homogeneous pieces, and products and adjoints multiply and invert the degrees. The following description is due to Bichon \cite{bich}.

\begin{proposition}\label{prop:marked}
For a faithful action of $\widehat\Gamma$ on a finite set, the orbits are of the form $\widehat A_i$, with $A_i\subset\Gamma$ finite abelian subgroups which together generate $\Gamma$. Conversely, any such family defines a faithful action on the disjoint union of the sets $\widehat A_i$. Explicitly, for $x,y\in\widehat A_i$, the entries of the magic unitary are $u^{(i)}_{xy}=p_{x^{-1}y}$, where
\[
 p_\eta=\frac{1}{|A_i|}\sum_{a\in A_i}\overline{\eta(a)}\,a,
\]
with zero entries between distinct blocks, after a suitable labelling of the points of each orbit.
\end{proposition}

\begin{proof}
Restrict attention to one orbit, on which the fixed functions are the constants. If $f$ is a nonzero homogeneous function, then $f^*f$ is fixed, so $f$ is a multiple of a unitary, and the same argument applied to $f^*f'$ shows that 2 functions of the same degree are proportional. Thus the degrees which occur form a finite subgroup $A$, which is abelian, because the functions commute and the product of 2 homogeneous unitaries never vanishes. Normalizing each homogeneous unitary to take the value $1$ at a chosen point, these unitaries multiply according to the group law of $A$, and span the algebra of functions on the orbit. The points of the orbit are therefore the characters of $A$, and labelling them by the inverses of these characters, Fourier inversion gives the displayed matrix.

Conversely, the elements $p_\eta$ are orthogonal projections summing to $1$, and we have $\Delta(p_\eta)=\sum_{\xi\zeta=\eta}p_\xi\otimes p_\zeta$. Thus the block matrix is magic, and satisfies the comultiplication formula. By Fourier inversion its coefficients generate exactly the group algebra of the subgroup generated by the $A_i$, which gives both faithfulness assertions.
\end{proof}

The projections $p_\eta$ are the spectral projections of the subgroup $A_i$, in any representation: $\rho(p_\eta)$ is the projection onto the vectors on which $A_i$ acts by the character $\eta$. This makes the model spaces easy to describe. For a cyclic block $A_i=\langle g_i\rangle$ of order $n_i$, with $w_i=e^{2\pi i/n_i}$, numbering the points by $\mathbb Z_{n_i}$ gives
\[
 u^{(i)}_{jk}=\frac{1}{n_i}\sum_{s=0}^{n_i-1}w_i^{s(j-k)}g_i^s,
\]
which is the spectral projection of $g_i$ for the eigenvalue $w_i^{k-j}$. A block of size $2$ has entries $(1+g_i)/2$ on the diagonal and $(1-g_i)/2$ off the diagonal, as in the example from Section 1. For $\mathbb Z_2*\mathbb Z_3$ with its 2 generator blocks, height one corresponds to dimension $6$: the involution must have 2 eigenspaces of dimension $3$, and the element of order $3$ must have 3 eigenspaces of dimension $2$.

\begin{proposition}\label{prop:duals}
For $G=\widehat\Gamma$ with orbit subgroups $A_i$, and $K=md$, the points of $X_G(m)$ are the unitary representations $\rho$ of $\Gamma$ on $\mathbb C^K$ satisfying, on each orbit subgroup,
\[
 \rho_{|A_i}\simeq(K/|A_i|)\lambda_{A_i},
\]
where $\lambda_{A_i}$ is the regular representation. At an admissible height, $G_u(m)$ is the dual of the quotient of $\Gamma$ by the intersection of the kernels $\ker\rho$, over all $\rho\in X_G(m)$.
\end{proposition}

\begin{proof}
The rank of $\rho(p_\eta)$ is the multiplicity of the character $\eta$ in $\rho_{|A_i}$, and requiring all these multiplicities to equal $K/|A_i|$ is precisely the restriction formula. Regarding the Hopf image, the map from $\Gamma$ to the unitaries of the model algebra has kernel the intersection of the kernels. Now every Hopf quotient of $\mathbb C[\Gamma]$ is the group algebra of a quotient group: the images of the group elements are group-like, distinct group-like elements are linearly independent, and they span the quotient. Thus the group kernel determines the Hopf image.
\end{proof}

In other words, inner faithfulness means that each $g\neq1$ is detected by some point of $X_G(m)$, that is, acts nontrivially in some balanced representation of the given dimension. By the character theory of the finite abelian group $A_i$, the balance condition can also be written as the vanishing of the trace of $\rho(a)$ for each $a\in A_i$ different from $1$. Thus $X_G(m)$ is the set of representations in which the nonidentity elements of the orbit subgroups have zero trace, a formulation that we will often use.

Let us emphasize that the action is part of the data: throughout, $A_i$ denotes a specified subgroup with its labelled characters, and fixed points of the action are discarded. For the trivial group we have $d=1$, and the model space is a point at every height. For a nontrivial group the orbit subgroups make $\Gamma$ finitely generated, even when it has no finite presentation, and this is enough for passing from the whole model space to finitely many of its points.

\begin{lemma}\label{lem:finite-witness}
For any $\widehat\Gamma\subset S_N^+$ and any admissible height $m$, finitely many points of $X_{\widehat\Gamma}(m)$ already have the Hopf image of the universal model at that height.
\end{lemma}

\begin{proof}
Using finitely many generators of $\Gamma$, we can view the model space inside a finite product of unitary groups. Evaluation of words is polynomial in the real and imaginary parts of the matrix entries, so the relators of $\Gamma$ cut out a real algebraic set, even if there are infinitely many relators, by the ascending chain condition on polynomial ideals. The balance condition adds the equations $Tr(\rho(a))=0$, for $a\in A_i$ different from $1$. Such a real algebraic set is a finite union of connected real analytic manifolds, called strata \cite{bcr}. On a stratum $V$, for each $w\in\Gamma$, the zero set of $\rho(w)-1$ is either all of $V$, or a closed set with empty interior, by analyticity. Since $\Gamma$ is countable, Baire's theorem gives a point of $V$ whose kernel is precisely the intersection of the kernels on $V$. Choosing such a point on each stratum gives the result, by Proposition~\ref{prop:duals}.
\end{proof}

We can now answer the 3 basic questions, which concern the existence of a suitable height. Recall that a group is residually finite when its elements different from $1$ survive in finite quotients, and that by Malcev's theorem \cite{mal}, finitely generated linear groups are residually finite.

\begin{theorem}\label{thm:dual-heights}
For a faithful action of $G=\widehat\Gamma$ with orbit subgroups $A_i$, the minimal heights are characterized as follows:
\begin{enumerate}
\item $h_{ex}<\infty$ precisely when $\Gamma$ has a finite quotient injective on each $A_i$.

\item $h_{lin}<\infty$ precisely when $\Gamma$ has a faithful finite dimensional unitary representation.

\item $h_{stat}<\infty$ precisely when $\Gamma$ is virtually abelian.
\end{enumerate}
In the second case there is a single balanced faithful representation of $\Gamma$ at some height, and it can be chosen to contain the trivial representation.
\end{theorem}

\begin{proof}
(1) The image of a balanced representation is injective on each $A_i$, because each element of $A_i$ different from $1$ has trace $0$. This image is a finitely generated linear group, hence residually finite by Malcev's theorem, and the product of finitely many finite quotients detects all the elements of the $A_i$ different from $1$. Conversely, if $Q$ is such a finite quotient, then the regular representation of $Q$ restricts to a multiple of the regular representation of each $A_i$, so it is balanced, and it contains the trivial representation.

(2) If the model is inner faithful, the direct sum of the finitely many points of Lemma~\ref{lem:finite-witness} is a faithful representation. Conversely, a faithful finite dimensional unitary representation $\sigma$ gives, by residual finiteness, a finite quotient $Q$ as in (1), and $\lambda_Q\otimes(1\oplus\sigma)$ is then balanced, because its character vanishes on each $A_i$ outside $1$, and contains both $1$ and $\sigma$.

(3) In the stationary case Proposition~\ref{prop:subhom} shows that $C^*(\Gamma)$ is subhomogeneous. In particular it is of type I, and by Thoma's theorem \cite{bchi,thoma} the group is virtually abelian. Conversely, assume that $\Gamma$ is virtually abelian, and choose a normal torsion-free abelian subgroup $\Lambda$ of finite index, for instance the normal core of a free abelian subgroup of finite index. Consider the induced representations $Ind_\Lambda^\Gamma\chi$, with $\chi\in\widehat\Lambda$. The basis indexed by the cosets of $\Lambda$ is permuted, up to phases, by each $A_i$, and since $A_i\cap\Lambda=\{1\}$ and $\Lambda$ is normal, this permutation of the cosets is free. Thus the character vanishes at each $a\in A_i$ different from $1$, and these points are balanced. Integrating over $\chi\in\widehat\Lambda$ with respect to the Haar measure gives the Haar trace. Indeed, off $\Lambda$ no coset is fixed, so the trace vanishes, and on $\Lambda$ the diagonal entries are evaluations of $\chi$ at conjugates of the element, which integrate to zero, except at the identity. Thus the model is stationary already in dimension $[\Gamma:\Lambda]$.
\end{proof}

The proof of (3) is the prototype of all our measure constructions: a stationary probability arises from integrating over the characters of an abelian subgroup, as in a Fourier series. The criteria above are about the existence of some height, and they can fail in a strong way. Existence can fail at every height with just 3 orbits, as follows.

\begin{proposition}\label{prop:seven-none}
There is a quantum subgroup of $S_7^+$ with orbit sizes $2,2,3$ satisfying $h_{ex}=\infty$.
\end{proposition}

\begin{proof}
On $\mathbb Z$ consider the reflections $r(j)=-j$ and $s(j)=1-j$, and the $3$-cycle $b=(0\,1\,2)$, and give the dual of $\Gamma=\langle r,s,b\rangle$ its 3 cyclic blocks. The translation $sr$ shifts by one, so $\Gamma$ contains all the $3$-cycles of consecutive integers. On a finite interval these generate the alternating group of the interval, by induction: adding the last $3$-cycle gives transitivity, and the stabilizer of the last point already contains the previous alternating group. Now for a finite quotient $Q$, choose an interval containing $0,1,2$ whose alternating group is simple, of order greater than $|Q|$. Its image in $Q$ must be trivial, so $b$ dies in every finite quotient, and Theorem~\ref{thm:dual-heights} excludes a balanced point at every height.
\end{proof}

On 6 points, already, the behavior at a fixed dimension and over all dimensions can differ. The example below uses the lamplighter construction, in which the lamps are involutions indexed by $\mathbb Z$, permuted by the infinite dihedral group.

\begin{proposition}\label{prop:six-lamps}
There is a quantum subgroup $G\subset S_6^+$ with 3 orbits of size $2$ for which we have $(h_{ex},h_{lin},h_{stat})=(1,\infty,\infty)$, although the balanced points over all heights are jointly inner faithful.
\end{proposition}

\begin{proof}
Let $B=\bigoplus_{j\in\mathbb Z}\mathbb Z_2$, with generators $b_j$, and let $D_\infty=\langle r,s\rangle$ act on the indices by the 2 reflections above. Take $\Gamma=B\rtimes D_\infty$, with its 3 generating involutions $b_0,r,s$. The character $\chi$ sending all 3 of them to $-1$ is the product of the total parity on $B$ and the reflection parity on $D_\infty$, so $1\oplus\chi$ is a balanced point at height one.

In a representation of dimension $K$, the commuting involutions coming from $B$ have at most $K$ joint characters, and the translation $sr$ permutes them. With $L=lcm(1,\ldots,K)$, conjugation by $(sr)^L$ preserves each joint character space, on which $b_0$ acts by a scalar. Hence $b_L$ and $b_0$ have the same image, and the element $b_0b_L\neq1$ lies in every kernel at this dimension. On the other hand, reducing the lamp indices modulo $n\geq3$, summing modulo $2$ the lamps in each residue class, and letting the 2 reflections act on the corresponding cycle gives finite quotients $(\mathbb Z_2)^n\rtimes D_{2n}$, where $D_{2n}$ has order $2n$. These preserve the orders of the 3 generators, and they separate the group elements, since a finite set of lamps is separated for $n$ large, and a nonidentity translation or reflection acts nontrivially on some such cycle. Their regular representations are balanced, and jointly faithful on $\Gamma$.
\end{proof}

\section{Free products and flag manifolds}\label{sec:free}

By Proposition~\ref{prop:duals}, a balanced representation is determined by its restrictions to the orbit subgroups, subject to the relations of $\Gamma$, and each restriction amounts to a choice of orthogonal eigenspaces of prescribed dimensions, that is, a point of a flag manifold. For a free product $A_1*\ldots*A_r$ there are no relations between the factors, so the flags can be chosen independently. The problem is then to show that a generic choice of flags gives a faithful representation.

For this purpose we use a unitary version of a conjugation argument of Shalen \cite{shalen}. Recall that a representation is projectively faithful when its composition with $U_K\to PU_K$ is injective, that is, when only the identity acts by a scalar.

\begin{lemma}\label{lem:unitary-free}
Let $\rho_i:\Gamma_i\to U_K$ be projectively faithful representations of 2 countable groups, with $K\geq2$. Then for almost every $U\in U_K$, with respect to the Haar measure, the representation of $\Gamma_1*\Gamma_2$ given by $\rho_1$ and $U\rho_2U^*$ is projectively faithful.
\end{lemma}

\begin{proof}
For a nonscalar unitary matrix $A$, the upper right entry in a varying orthonormal basis is not identically zero, because otherwise we would have $\langle Av,w\rangle=0$ for all orthogonal unit vectors $v,w$, and every vector would be an eigenvector. The same holds for the lower left entry. By analyticity and countability, we can therefore choose bases such that $(\rho_1(a))_{K1}\neq0$ and $(\rho_2(b))_{1K}\neq0$, for any $a,b\neq1$. Such independent changes of basis do not affect the assertion, which concerns almost every relative conjugation.

Consider now $D(t)=diag(t,1,\ldots,1,t^{-1})$. For a cyclically reduced mixed word $a_1b_1\ldots a_lb_l$, the trace of its image, after conjugating the second representation by $D(t)$, is a Laurent polynomial in $t$, whose coefficient of $t^{2l}$ is as follows:
\[
 \prod_{j=1}^l(\rho_1(a_j))_{K1}(\rho_2(b_j))_{1K}\neq0.
\]
Indeed, the only entry of $D(t)BD(t)^{-1}$ having weight $t^2$ is the entry $(1,K)$, and the top coefficient is obtained by multiplying these entries with the entries $(K,1)$ of the matrices $\rho_1(a_j)$. On the other hand, the determinant of the word is constant in $t$, so only finitely many scalar matrices can occur as values of this word, and the nonconstant trace takes, for some $|t|=1$, a value different from their traces. Thus the set of $U$ at which the word is scalar is a proper real analytic subset of the connected group $U_K$, which has Haar measure zero. A countable union of such sets takes care of all the mixed words, and the elements conjugate into a factor are already detected projectively.
\end{proof}

Let us return to the flag manifolds. Fix a basis of $\mathbb C^K$ and label the characters of each orbit subgroup. A restriction to $A_i$ amounts to $|A_i|$ orthogonal subspaces of dimension $K/|A_i|$, indexed by the characters, so writing $X=X_G(m)$, we have an embedding of $X$ as a closed subspace of the following product:
\[
 Y=\prod_{i=1}^rU_K/(U_{K/|A_i|})^{|A_i|}.
\]
We endow each flag manifold with the image of the Haar measure of $U_K$, and $Y$ with the product $\nu$ of these probabilities. In other words, $\nu$ is the law of a random point whose flags are rotated by independent Haar unitaries.

\begin{theorem}\label{prop:marked-flags}
Let $q:A_1*\ldots*A_r\to\Gamma$ be the canonical quotient map. If $q$ is an isomorphism, then $X=Y$, and $\nu$-almost every point of $Y$ is a projectively faithful representation of $\Gamma$. If $\ker q\neq1$, then $\nu(X)=0$. These assertions hold at every height.
\end{theorem}

\begin{proof}
An element of $A_i$ different from $1$ acts in the regular representation by a permutation matrix without fixed points, which is not scalar. Thus each multiple of a regular representation is projectively faithful. For $r\geq2$, we can apply Lemma~\ref{lem:unitary-free} to the first 2 factors, then successively to each further factor, and Fubini's theorem shows that almost every choice of independent conjugating unitaries gives a projectively faithful representation of the free product. Now every point of $Y$ is a representation of the free product, and it is a representation of $\Gamma$ precisely when it kills $\ker q$. If $\ker q\neq1$, this happens on a set of measure zero, because almost every point is faithful.
\end{proof}

This proves Theorem~\ref{main:flags}. As explained in the introduction, the measure $\nu$ is natural, but is not the right one for stationarity, and indeed stationarity can rarely be achieved for free products. The following statement applies even when the factors have relations.

\begin{corollary}\label{cor:free-stat}
For the free product of 2 nontrivial group duals acting on disjoint sets, the stationary height is finite precisely when both factors have order $2$, and in that case the stationary height is one.
\end{corollary}

\begin{proof}
If one factor has distinct elements $a,a'\neq1$, and the other has an element $b\neq1$, the words $ab,a'b$ generate a free semigroup, by the normal form theorem for free products. Thus the group has exponential growth. On the other hand, a finitely generated virtually abelian group has polynomial growth, as its lattice of finite index does, so Theorem~\ref{thm:dual-heights} excludes stationarity. If both factors have order $2$, the orbit subgroups are the 2 factors, possibly repeated, and repetitions give the same restriction conditions. We are therefore left with the infinite dihedral group, which is treated below.
\end{proof}

The simplest example is $\Gamma=\mathbb Z_2*\mathbb Z_2$, the infinite dihedral group, acting on $4$ points. Here $d=2$, and a point of $X(1)$ consists of 2 reflections $\rho(g_i)=1-2P_i$, with $P_i$ the projection onto a line $l_i\subset\mathbb C^2$, so that $X(1)=P^1(\mathbb C)\times P^1(\mathbb C)$, which is a product of 2 spheres. The relevant parameter is the angle between the 2 lines.

\begin{theorem}\label{thm:dihedral}
For $\Gamma=\mathbb Z_2*\mathbb Z_2$, write $|\langle\xi_1,\xi_2\rangle|^2=\cos^2(\theta/2)$, with $\theta\in[0,\pi]$, for unit vectors $\xi_i\in l_i$. Then a probability on $X(1)=P^1(\mathbb C)\times P^1(\mathbb C)$ is stationary precisely when $\theta$ is uniform on $[0,\pi]$. In particular $h_{ex}=h_{lin}=h_{stat}=1$, and the product of the invariant probabilities of the 2 spheres is not stationary.
\end{theorem}

\begin{proof}
With $R_i=1-2P_i$ we have $Tr(R_1R_2)=2-2-2+4Tr(P_1P_2)=4\cos^2(\theta/2)-2=2\cos\theta$, and $\det(R_1R_2)=1$, so the eigenvalues of $R_1R_2$ are $e^{\pm i\theta}$. The elements of $\Gamma$ are the powers $(g_1g_2)^k$, with $k\in\mathbb Z$, which have normalized trace $\cos(k\theta)$, and the reflections, which are conjugate to $g_1$ or $g_2$, and have normalized trace $0$. Thus stationarity means that $\int\cos(k\theta)\,d\mu=0$ for any $k\geq1$, and since the functions $\cos(k\theta)$ with $k\geq0$ span a dense subspace of $C[0,\pi]$, this means that $\theta$ is uniform. The points with $\theta/\pi\notin\mathbb Q$ are faithful, which gives $h_{lin}=1$. Finally, for the product probability, $|\langle\xi_1,\xi_2\rangle|^2$ is uniform on $[0,1]$, so $\cos\theta$ is uniform on $[-1,1]$, and we obtain the following nonzero value:
\[
 \int\cos(2\theta)=\frac{1}{2}\int_{-1}^1(2t^2-1)dt=-\frac{1}{3}.
\]
Thus the product probability is not stationary, as claimed.
\end{proof}

To obtain a stationary invariant probability, we keep the first point of $S^2\times S^2$ fixed, and move the second point along the meridian through the first point, by changing the angle as follows:
\[
 \theta\to\frac{\pi}{2}(1-\cos\theta).
\]
This is a homeomorphism of $S^2\times S^2$, because the new angle is strictly increasing in the old one, and the endpoints, where the meridian is not defined, are fixed. This homeomorphism sends the product probability to a law with uniform angle. Thus, by conjugating the action of $SO_3\times SO_3$ by this homeomorphism, we obtain a transitive compact group action whose invariant probability is stationary.

For the free products of cyclic groups, here is a second construction of faithful points, using a single symmetric power, which also gives the first 2 heights directly. We use the Klein combination theorem, see \cite{mas}, which produces free products of cyclic groups inside $PSL_2(\mathbb C)$.

\begin{theorem}\label{thm:freeprod}
Let $\Gamma=\mathbb Z_{n_1}*\ldots*\mathbb Z_{n_r}$, with $r\geq2$ and $n_i\geq2$, and $d=lcm(n_1,\ldots,n_r)$. Then almost all points of the model space $X(1)=\prod_iU_d/(U_{d/n_i})^{n_i}$ are faithful representations of $\Gamma$. Thus $h_{ex}=h_{lin}=1$, while $h_{stat}$ is $1$ for $\Gamma=\mathbb Z_2*\mathbb Z_2$, and $\infty$ otherwise.
\end{theorem}

\begin{proof}
For a word $g\neq1$, its identity locus on the connected product of flag manifolds is real analytic, so it is either everything, or of measure zero. Since there are countably many words, it is enough to show that each $\gamma\neq1$ acts nontrivially at some point of $X(1)$. By the Klein combination theorem, there are elliptic elements $a_i\in PSL_2(\mathbb C)$ of orders $n_i$ generating a copy of $\Gamma$, and for $\mathbb Z_2*\mathbb Z_2$ we can simply take $z\to1/z$ and $z\to2/z$. Lift each $a_i$ to $A_i\in SL_2(\mathbb C)$, with eigenvalues $\mu_i^{\pm1}$, where $\mu_i^2$ is a primitive root of unity of order $n_i$. Let $S$ be the representation of $SL_2(\mathbb C)$ on the homogeneous polynomials of degree $d-1$ in 2 variables. The eigenvalues of $S(A_i)$ are the numbers $\mu_i^{d-1-2j}$ with $j=0,\ldots,d-1$, so the matrix $\rho(g_i)=\mu_i^{1-d}S(A_i)$ has eigenvalues $\mu_i^{-2j}$, which run $d/n_i$ times over the roots of unity of order $n_i$, because $n_i$ divides $d$. These matrices are diagonalizable, so $\rho(g_i)^{n_i}=1$, and we obtain a representation $\rho:\Gamma\to GL_d(\mathbb C)$, which is faithful, because $S(A)$ is scalar only for $A=\pm1$.

Now let $O_i\subset GL_d(\mathbb C)$ be the conjugacy class of the diagonal unitary $D_i$ having the same eigenvalues as $\rho(g_i)$. This is an irreducible complex variety, in which the unitary conjugacy class of $D_i$ is Zariski dense, because $U_d$ is Zariski dense in $GL_d(\mathbb C)$. Thus $X(1)$ is Zariski dense in $\prod_iO_i$. For $\gamma\neq1$, the polynomial map $\prod_iO_i\to M_d(\mathbb C)$ given by the word $\gamma$ is not equal to $1$ at the point $(\rho(g_i))_i$, so the set where it equals $1$ is a proper Zariski closed subset, which cannot contain $X(1)$. Regarding stationarity, $\mathbb Z_2*\mathbb Z_2$ was treated in Theorem~\ref{thm:dihedral}, and in the other cases the factors can be grouped into 2 nontrivial free factors, one of them of order greater than $2$, so Corollary~\ref{cor:free-stat} applies.
\end{proof}

The program \texttt{freeproducts.py} checks the dihedral moments of Theorem~\ref{thm:dihedral}, and the eigenvalue count in the symmetric power. For $\mathbb Z_2*\mathbb Z_3=PSL_2(\mathbb Z)$ it uses the following lifts:
\[
 A_1=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 A_2=\begin{pmatrix}0&-1\\1&1\end{pmatrix}.
\]
In degree $5$, corresponding to $d=6$, the program finds that none of the $441$ reduced words of lengths $1$ to $12$ has scalar image.

\section{Hopf images at a given height}\label{sec:products}

The free products are also useful for understanding what happens at a given height, and this is where projective faithfulness enters. The product of 2 balanced model spaces in a common dimension parametrizes the free product, acting on the disjoint union of the 2 sets \cite{wa1}. To compute the Hopf image, however, we must keep track of the elements of a factor which act by scalars in all the representations of the given dimension, because such scalars commute with everything, and produce relations in the free product.

\begin{theorem}\label{thm:projective-free}
Let $G_i=\widehat\Gamma_i$, with $i=1,2$, be nontrivial quantum permutation groups acting on disjoint sets, and consider the resulting action of $G=\widehat{\Gamma_1*\Gamma_2}$. In any dimension $K$ divisible by all the orbit sizes, the following are equivalent:
\begin{enumerate}
\item The universal balanced model of the free product in dimension $K$ exists, and is inner faithful.

\item The free product has a single faithful balanced representation of dimension $K$.

\item Each $G_i$ has a projectively faithful balanced representation of dimension $K$.
\end{enumerate}
When these conditions hold, the representation in (2) can be chosen projectively faithful.
\end{theorem}

\begin{proof}
A pair of balanced representations of the 2 factors in the same dimension gives a balanced representation of the free product, by its universal property. Thus (3) implies (2), by Lemma~\ref{lem:unitary-free}, and (2) implies (1). For the converse we use the following elementary fact: finitely many nontrivial normal subgroups of a nontrivial free group have nontrivial intersection. In rank one this follows from divisibility. In higher rank, the centralizer of an element different from $1$ is cyclic, and the conjugates of such an element cannot all lie in this cyclic subgroup, because the normalizer of a maximal cyclic subgroup is itself. Hence 2 nontrivial normal subgroups contain elements with nontrivial commutator, and induction gives the assertion.

Assume now that (1) holds, and that the first factor has no projectively faithful balanced point. Decompose its model space into strata, as in Lemma~\ref{lem:finite-witness}. On each stratum $V_j$ there is some $a_j\neq1$ which acts by a scalar at every point, because otherwise Baire's theorem, applied to the countably many scalar loci, would give a projectively faithful point. Fix $b\neq1$ in the second factor, and consider the commutators $w_j=[a_j,b]$. By the normal form theorem they are nontrivial, and belong to the following subgroup:
\[
 F=\ker(\Gamma_1*\Gamma_2\to\Gamma_1\times\Gamma_2).
\]
This subgroup is free, because it meets every conjugate of the factors trivially, and so acts freely on the Bass--Serre tree of the free product. By the elementary fact above, the normal closures in $F$ of the elements $w_j$ have a common element $w\neq1$. At every balanced point of the free product, the restriction to the first factor belongs to some $V_j$, so the point kills $w_j$, because $a_j$ acts by a scalar, and therefore kills $w$. This contradicts (1), and interchanging the factors proves (3).
\end{proof}

The next example shows how such a scalar produces an extra relation in the Hopf image, even though each factor is inner faithful at the given height. We write $\langle\langle x\rangle\rangle$ for the normal subgroup generated by an element $x$.

\begin{theorem}\label{thm:six-dihedral}
Let $D=\langle a,b|a^2=b^2=(ab)^4=1\rangle$ be the dihedral group of order $8$, let $c$ be the generator of $\mathbb Z_2$, and consider $\Gamma=D*\langle c\rangle$ with its action given by 3 blocks of size $2$. Both factors are inner faithful at height one, and for the free product, the heights are as follows:
\[
 (h_{ex},h_{lin},h_{stat})=(1,2,\infty).
\]
With $z=(ab)^2$, the Hopf image at height one is the dual of $\Gamma/\langle\langle[z,c]\rangle\rangle$.
\end{theorem}

\begin{proof}
Represent $a,b$ by the following real unitary matrices:
\[
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
This gives a faithful representation of $D$, sending $z$ to $-1$. Both generators have traceless images, and $c$ can be independently represented by any traceless involution. However, in every unitary representation of $D$ of dimension $2$, the central element $z$ acts by a scalar: in an irreducible representation by Schur's lemma, and in a sum of characters because $z=[a,b]$ acts as the identity. Hence every point kills $[z,c]$, which is a nontrivial reduced word in $\Gamma$.

To identify the whole kernel, let $Q=\Gamma/\langle\langle[z,c]\rangle\rangle$. In $Q$ the subgroup generated by $z$ is central, and $Q/\langle z\rangle=(D/\langle z\rangle)*\langle c\rangle$. Use $X,Z$ for $D$, and a varying unitary conjugate of $Z$ for $c$. The induced projective representation of $D/\langle z\rangle$ is faithful. For a cyclically reduced mixed word in the quotient, choose lifts of its letters to $D$ and $\langle c\rangle$. All the lifted letters are nonscalar, so the trace computation in Lemma~\ref{lem:unitary-free} applies to these matrices, and multiplying the lifted word by $z$ only changes the sign of its image. Thus, outside a countable union of null sets, every mixed word has nonscalar image, and the same holds for the elements projecting to conjugates of elements of the factors different from $1$. Finally $z$ itself has image $-1$, so almost every one of these points is faithful on $Q$.

In dimension $4$, use $(X,Z)\oplus1\oplus\chi$ for $D$, where $\chi(a)=\chi(b)=-1$. Both generators are traceless, and the trivial summand makes this faithful representation projectively faithful. For $c$ take $diag(1,1,-1,-1)$. Theorem~\ref{thm:projective-free} gives inner faithfulness in dimension $4$, and Corollary~\ref{cor:free-stat} gives the stationary height.
\end{proof}

This computation is the first member of an infinite family. Let $s=2^n$ with $n\geq1$, and let $E_n\subset U_s$ be generated by the matrices $X_j,Z_j$ acting as $X,Z$ on the $j$-th factor of $(\mathbb C^2)^{\otimes n}$. These are the extraspecial groups of plus type, of order $2s^2$, and we give their duals the action having one block of size $2$ for each of the $2n$ generators. The finite group census in \cite{ota} also contains a height one obstruction, for the extraspecial group of minus type of order $32$.

\begin{proposition}\label{prop:extra-heights}
For the above actions, and for the free product with $\mathbb Z_2$ acting by an additional block of size $2$, the heights are as follows:
\[
\begin{array}{|c|c|c|c|}
\hline
 & h_{ex}&h_{lin}&h_{stat}\\
\hline
\widehat E_n & 1 & 2^{n-1} & 2^{n-1}\\
\hline
\widehat{E_n*\mathbb Z_2} & 1 & 2^{n-1}+1 & \infty\\
\hline
\end{array}
\]
For $n=1$ we recover the dihedral group of order $8$, and Theorem~\ref{thm:six-dihedral}.
\end{proposition}

\begin{proof}
The products $\pm\prod_jX_j^{p_j}Z_j^{q_j}$, with $p_j,q_j\in\{0,1\}$, are distinct and exhaust $E_n$, by the tensor product basis of $M_s(\mathbb C)$. The commutator subgroup is generated by $z=-1$, and the abelianization has order $s^2$. The defining representation $V$ is irreducible, since its matrices span $M_s(\mathbb C)$, and the $s^2$ characters together with $V$ account for the sum of squares $s^2+s^2=|E_n|$, so these are all the irreducible representations. Let $\chi$ be the character sending all generators to $-1$. Then $1\oplus\chi$ gives existence in dimension $2$. In dimension below $s$ every representation kills $z$, while $V$ is faithful and balanced in dimension $s$.

For stationarity in dimension $s$, give weight $1/2$ to $V$. For the other half, take a uniformly random character $\psi$, and the balanced representation consisting of $s/2$ copies of $\psi\oplus\psi\chi$. This gives total weight $1/(2s^2)$ to the normalized trace of each character and $1/2$ to that of $V$, which is precisely the Haar trace. This proves the first line of the table.

In dimension $s$ every representation is either $V$ or a sum of characters, so $z$ always acts by a scalar, and Theorem~\ref{thm:projective-free} excludes inner faithfulness for the free product in dimension $s$ and below. In dimension $s+2$, the representation $V\oplus1\oplus\chi$ is balanced and projectively faithful, and the other factor has a traceless involution of the same size. This gives the second line, by Theorem~\ref{thm:projective-free} and Corollary~\ref{cor:free-stat}.
\end{proof}

The program \texttt{subgroup\_heights.py} checks the stationary trace on all elements of $E_n$, for $n=1,2,3,4$. For the dihedral example on 6 points, it also checks a point of the model space in dimension $4$ at which $[z,c]$ acts by $-1$.

\section{Block rotations}\label{sec:rotations}

We now turn to the second half of the paper, concerning the symmetries of the model space. As explained in the introduction, the product probability on the flag manifolds rarely gives the Haar trace, and the natural question is whether the model space is homogeneous, with an invariant probability which is stationary. The most natural symmetries to look at are the changes of basis. A change of basis on a single orbit block moves the corresponding flag, and in order to act on the model space, a tuple of such changes of basis must preserve the relations of $\Gamma$.

To be more precise, let $P=PU_K$ be the projective unitary group, and consider the following group, where each coordinate $U_i$ conjugates the restriction to the $i$-th orbit subgroup:
\[
 L=\left\{(U_1,\ldots,U_r)\in P^r\Big|(U_1,\ldots,U_r)X=X\right\}.
\]
We call $L$ the block rotation group. It is closed in $P^r$, and contains the diagonal subgroup $\Delta P$ of simultaneous conjugations. When $L$ acts transitively on $X\neq\emptyset$, we denote by $\mu_L$ its unique invariant probability. The first observation is that $L$ has a very simple structure.

\begin{lemma}\label{lem:block-partition}
There is a partition of the set of orbit blocks such that $L$ consists of the tuples which are constant on each part. In particular, under the Haar measure of $L$, the rotations attached to different parts are independent.
\end{lemma}

\begin{proof}
Let $\mathfrak p=\mathfrak{su}(K)$. The Lie algebra of $L$ is a submodule of $\mathfrak p\otimes\mathbb R^r$ for the diagonal adjoint action. The adjoint module is absolutely irreducible, because its complexification is the simple Lie algebra $\mathfrak{sl}_K(\mathbb C)$, so this submodule is of the form $\mathfrak p\otimes V$, for a real subspace $V\subset\mathbb R^r$. The diagonal subgroup gives $1\in V$, and taking Lie brackets shows that $V$ is closed under coordinatewise multiplication. Now identify 2 coordinates when all the elements of $V$ agree on them. A generic element of $V$ takes distinct values on the resulting parts, so polynomial interpolation produces their characteristic functions inside $V$, and $V$ consists of all the functions which are constant on the parts. This identifies the identity component of $L$. Its normalizer in $P^r$ is itself, because conjugations agreeing on $P$ differ by an element of its trivial center, so it is all of $L$.
\end{proof}

For each part $I$, let $\Gamma_I$ be the subgroup generated by the $A_i$ with $i\in I$. Assuming $X\neq\emptyset$, the group $L$ acts transitively on $X$ exactly when, for each $I$, the restrictions of the points $\rho\in X$ to $\Gamma_I$ are all unitarily equivalent. Indeed, in this case we can choose a conjugating unitary independently on each part. In this situation, fixing $\rho\in X$, we have the following formula, where the denominator is the centralizer of the image of $\Gamma_I$:
\[
 X\simeq\prod_IU_K/C_{U_K}(\rho(\Gamma_I)).
\]
Each factor parametrizes a restricted representation, written in all possible bases. Moreover, almost every point has as kernel the intersection of the kernels over $X$. Indeed, for each element outside this intersection, the equation $\rho_x(g)=1$ defines a proper analytic zero set on the connected group $L$ parametrizing the points $x$ of the orbit, and $\Gamma$ is countable. Thus, in this situation, inner faithfulness of the universal model implies faithfulness almost everywhere.

The following result shows that the block rotations produce stationary measures only in the most degenerate situation, where the model space is a single unitary orbit. We denote by $\lambda_\Gamma$ the regular representation of a finite group $\Gamma$.

\begin{theorem}\label{thm:block-stationary}
For a nontrivial group $\Gamma$ with given action, and a given dimension $K$, the following are equivalent:
\begin{enumerate}
\item $X$ is nonempty, $L$ acts transitively on $X$, and $\mu_L$ is stationary.

\item $\Gamma$ is finite, $|\Gamma|$ divides $K$, and every conjugacy class of $\Gamma$ meets some $A_i$.
\end{enumerate}
In this case $X$ is the unitary orbit of $(K/|\Gamma|)\lambda_\Gamma$, and every point has the Haar trace.
\end{theorem}

\begin{proof}
Assume first that the partition in Lemma~\ref{lem:block-partition} has 2 different parts, and choose elements different from $1$ in an orbit subgroup of each part. Their images $A,B$ are traceless unitaries at every balanced point. On an orbit of $L$ with its invariant probability the 2 parts rotate independently, and lifting these rotations to $U_K$, their relative conjugating unitary $U$ is Haar distributed. With the normalized trace, we have:
\[
 \int_{U_K}tr(AUBU^*A^*UB^*U^*)\,dU=-\frac{1}{K^2-1}.
\]
Indeed, averaging the conjugation operator $T\to BTB^*$ over changes of basis gives an operator on $M_K(\mathbb C)$ which is the identity on the scalars, and a scalar on the traceless matrices, by irreducibility. Its trace as an operator on $M_K(\mathbb C)$ is $|Tr(B)|^2=0$, so this scalar is $-1/(K^2-1)$, and applying the operator to $A^*$ gives the formula. On the other hand, the Haar trace of the commutator is $0$ or $1$, so stationarity fails.

Thus a transitive stationary $L$ must act by simultaneous conjugations. Pick $\rho\in X$. The normalized character is constant along the orbit, hence $tr(\rho(g))=\delta_{g,1}$, and so the matrices $\rho(g)$ are orthonormal in $M_K(\mathbb C)$, for the normalized Hilbert--Schmidt scalar product. It follows that $\Gamma$ is finite. Since $Tr\circ\rho$ is $K/|\Gamma|$ times the regular character, the multiplicity of the trivial representation shows that $|\Gamma|$ divides $K$, and $\rho$ is the indicated multiple of the regular representation.

It remains to show that the orbit subgroups must meet every conjugacy class. Assume that the class of $g$ is missed, and let $C=\langle g\rangle$ and $n=|C|$. Each intersection $C\cap tA_it^{-1}$ is then a proper subgroup of $C$. For each prime $p|n$ choose a character $\eta_p$ of $C$ of order $p$, and consider the following virtual character of $C$:
\[
 v=\prod_{p|n}(1-\eta_p).
\]
This vanishes on each proper subgroup of $C$, because such a subgroup is contained in the kernel of some $\eta_p$. When expanded, $v$ is a combination of distinct characters with coefficients $\pm1$, because the orders $p$ are distinct primes, and the coefficient of the trivial character is $1$. Hence $\lambda_C-v$ is an actual representation of dimension $n$, with no trivial summand. Consider now the following representation:
\[
 \sigma=Ind_C^\Gamma(\lambda_C-v).
\]
This has dimension $|\Gamma|$, and no trivial summand, by Frobenius reciprocity. However, its character agrees with the regular character on each $A_i$, because the induced character formula evaluates $v$ only at elements of the proper intersections $C\cap tA_it^{-1}$. Adding $K/|\Gamma|-1$ copies of the regular representation gives a second balanced point, which is not equivalent to the regular multiple, contradicting the transitivity of the simultaneous conjugations.

Conversely, if every conjugacy class meets some $A_i$, every balanced character vanishes outside the identity. When $|\Gamma|$ divides $K$, its value at the identity specifies the regular multiple in the statement, which exists, and is stationary.
\end{proof}

Thus, at least as far as the block rotations are concerned, the condition that the orbit subgroups meet all the conjugacy classes is the key one. Here is a reformulation of the result, in terms of the existence of such actions, where we recall that a $p$-Sylow subgroup is a maximal subgroup whose order is a power of the prime $p$.

\begin{corollary}\label{cor:block-sylow}
The dual of a discrete group $\Gamma$ has a faithful action on a finite set, and a finite height at which the block rotations act transitively with stationary invariant probability, precisely when $\Gamma$ is finite. If the height is required to be one, these groups are the finite groups with abelian Sylow subgroups. If moreover the orbit subgroups are required to be cyclic, the condition becomes that all Sylow subgroups are cyclic.
\end{corollary}

\begin{proof}
The trivial group has a one-point model at every height. For any other finite group, take as orbit blocks all the nontrivial cyclic subgroups, and $K=|\Gamma|$. At height one we have $K=d$, which divides $|\Gamma|$, so the theorem forces $d=|\Gamma|$. Thus, for each prime $p$ dividing the order, some abelian orbit subgroup must contain a $p$-Sylow subgroup. Conversely, if all Sylow subgroups are abelian, take as orbit subgroups a Sylow subgroup for each prime, and all the cyclic subgroups, which meet all the conjugacy classes and generate $\Gamma$. Then $d=|\Gamma|$. The same argument with cyclic blocks gives the last assertion.
\end{proof}

\section{Finite groups and homogeneity}\label{sec:finite}

For a finite group, we can go beyond the block rotations, and study arbitrary continuous transitive actions on $X$, of arbitrary compact groups. The point is that in this case the model space is a finite union of explicit homogeneous spaces of $U_K$, which can be compared by using topology.

To be more precise, let $\rho_1,\ldots,\rho_s$ be representatives of the unitary equivalence classes of balanced representations of dimension $K$, and let $\mathcal O_j$ be the conjugacy orbit of $\rho_j$. These data can be obtained from the character table of $\Gamma$. If we write $\rho_j=\oplus_\alpha\alpha^{\oplus n_{j\alpha}}$, the multiplicities $n_{j\alpha}\geq0$ are the integer solutions of the restriction equations $\rho_{j|A_i}\simeq(K/|A_i|)\lambda_{A_i}$. The stabilizer of $\rho_j$ in $U_K$ acts on each multiplicity space as $U_{n_{j\alpha}}$, and as the identity on the irreducible factor. This describes each $\mathcal O_j$ as an explicit quotient of $U_K$.

\begin{proposition}\label{prop:finite-homogeneous}
Assume that $\Gamma$ is finite, and $s\geq1$. Then $X$ has a transitive compact group action precisely when $\mathcal O_1,\ldots,\mathcal O_s$ are pairwise homeomorphic. For any such action, the invariant probability is stationary precisely when $\rho_1\oplus\ldots\oplus\rho_s$ is a multiple of $\lambda_\Gamma$.
\end{proposition}

\begin{proof}
There are finitely many multiplicity vectors in dimension $K$, and their orbits are connected and compact, so each of them is a connected component of $X$, open in $X$. A transitive action maps any component homeomorphically onto any other. Conversely, homeomorphisms from $\mathcal O_1$ onto the other components identify $X$ with $\mathcal O_1\times\{1,\ldots,s\}$, and conjugation on $\mathcal O_1$ together with the permutations of the finite set give a transitive action of $U_K\times S_s$.

Under any transitive compact action, the components have equal mass $1/s$. Since the character is constant on each component, the integral of the normalized trace at $g$ is given by:
\[
 \int tr(\rho(g))\,d\mu(\rho)=\frac{1}{sK}\sum_{j=1}^sTr(\rho_j(g)).
\]
This equals $\delta_{g,1}$ for any $g$ precisely when the character of the direct sum is $sK/|\Gamma|$ times the regular character. In this case $sK/|\Gamma|$ is the multiplicity of the trivial representation, so it is an integer.
\end{proof}

Our first main result for finite groups determines, from the orbit subgroups, whether there are infinitely many homogeneous model spaces. Here homogeneity allows any continuous transitive action of a compact group, and we count only the admissible heights, at which the model space is nonempty.

\begin{theorem}\label{thm:finite-homogeneous-heights}
Let $G=\widehat\Gamma$, with $\Gamma$ finite and nontrivial, and let $h=|\Gamma|/d$.
\begin{enumerate}
\item If every conjugacy class meets some $A_i$, the admissible heights are the multiples $qh$ with $q\geq1$, at height $qh$ the space is the unitary orbit of $q\lambda_\Gamma$, and every point has the Haar trace.

\item If some conjugacy class is missed, a homogeneous model space can occur only at the first admissible height in a nonzero residue class modulo $h$. In particular, there are at most $h-1$ homogeneous heights.
\end{enumerate}
Thus homogeneity in dimension $|\Gamma|$, homogeneity at infinitely many heights, and the condition on the conjugacy classes are equivalent.
\end{theorem}

\begin{proof}
(1) A balanced character vanishes on all the elements different from $1$ of the conjugates of the $A_i$. If these exhaust $\Gamma-\{1\}$, the character is $K/|\Gamma|$ times the regular character. Its trivial multiplicity forces $|\Gamma|$ to divide $K$, and every such multiple occurs.

(2) Assume that some conjugacy class is missed. With $C$ and $v$ as in the proof of Theorem~\ref{thm:block-stationary}, let $w=Ind_C^\Gamma v$. Its restriction to each $A_i$ vanishes, and its trivial coefficient is $1$. Both $\lambda_C+v$ and $\lambda_C-v$ are actual characters, because the coefficients of $v$ are $0,1,-1$, and by inducing, $\lambda_\Gamma+w$ and $\lambda_\Gamma-w$ are actual balanced characters of dimension $|\Gamma|$.

Now take a balanced representation $\rho$ of dimension $K_0$, the case $K_0=0$ being allowed. In dimension $K=K_0+|\Gamma|$, the 3 characters $\chi_\rho+\lambda_\Gamma-w$, $\chi_\rho+\lambda_\Gamma$ and $\chi_\rho+\lambda_\Gamma+w$ are all balanced. Write their multiplicity vectors as $b-z$, $b$, $b+z$, with $z\neq0$. For a multiplicity vector $a$, the real dimension of the unitary orbit is $K^2-\sum_\alpha a_\alpha^2$, by the stabilizer formula above. Since we have
\[
 ||b-z||^2+||b+z||^2=2||b||^2+2||z||^2,
\]
the 3 connected components cannot all have the same dimension, and so no compact group acts transitively on the model space in dimension $K_0+|\Gamma|$.

Adding $\lambda_\Gamma$ increases the height by $h$, and preserves the balance. Starting at the first admissible height in a given residue class, all subsequent heights in that class are admissible, and are excluded by the above argument. In the zero residue class we can start with $K_0=0$, so all positive multiples of $h$ are excluded.
\end{proof}

At $K=q|\Gamma|$ the obstruction can be seen by looking at the regular orbit alone. With $e_\alpha=\dim\alpha$, among the multiplicity vectors $a$ satisfying $\sum_\alpha e_\alpha a_\alpha=K$, the quantity $\sum_\alpha a_\alpha^2$ is uniquely minimized by $a_\alpha=qe_\alpha$, by the Cauchy--Schwarz inequality and $\sum_\alpha e_\alpha^2=|\Gamma|$. Thus the orbit of $q\lambda_\Gamma$ has strictly larger dimension than any other component, if there is one.

For an abelian group $\Gamma$, there is an arithmetic criterion at the remaining heights as well. Let $n_\chi$ be the multiplicity of the character $\chi\in\widehat\Gamma$. The allowed vectors $n=(n_\chi)_{\chi\in\widehat\Gamma}$ in dimension $K$ are the integer solutions $n\geq0$ of the following equations, one for each $i$ and each $\eta\in\widehat A_i$:
\[
 \sum_{\chi_{|A_i}=\eta}n_\chi=\frac{K}{|A_i|}.
\]
Each component of the model space is then a flag manifold, and we can use the classical topology of the flag manifolds, more precisely their Betti numbers, in order to compare them.

\begin{proposition}\label{prop:abelian-homogeneous}
Assume that $\Gamma$ is finite abelian, and that the dimension $K$ is admissible. Then the model space is homogeneous precisely when all the allowed multiplicity vectors have the same entries, up to permutation. In this case the invariant probability of any transitive compact action is stationary.
\end{proposition}

\begin{proof}
For a multiplicity vector $n$, the component is the flag manifold $U_K/\prod_{n_\chi>0}U_{n_\chi}$, and permuting the multiplicities conjugates the stabilizer. Conversely, the even Betti numbers of this manifold have the following generating polynomial:
\[
 P_n(t)=\frac{[K]_t!}{\prod_\chi[n_\chi]_t!},\qquad
 [j]_t!=\prod_{l=1}^j(1+t+\ldots+t^{l-1}).
\]
Indeed, its Schubert cells are indexed by the words having $n_\chi$ letters $\chi$, the complex dimension of a cell is the number of inversions of its word, and counting words by inversions gives this Gaussian multinomial, see \cite{et}. For $j\geq2$, the exponent of the $j$-th cyclotomic polynomial in the denominator is $\sum_\chi[n_\chi/j]$, the integer parts being taken. Starting with $j=K$ and going down to $j=2$, this recovers the number of entries equal to each $j$, because the larger entries are already known. The sum $K$ then gives the number of entries $1$, and $|\Gamma|$ gives the number of zeros. Thus homeomorphic components have the same multiplicities up to permutation, and Proposition~\ref{prop:finite-homogeneous} gives the criterion.

Under a transitive compact action, all components have equal mass. The allowed vectors are permuted by the tensor products with the characters of $\Gamma$, which act transitively on $\widehat\Gamma$, so the average multiplicity vector is constant, with all coordinates $K/|\Gamma|$. Its normalized character is therefore the Haar trace.
\end{proof}

As an example, take $\Gamma=A\times B$ with the 2 coordinate subgroups as orbit blocks, where $A,B$ are nontrivial finite abelian groups, of orders $a,b$. The multiplicities form an $a\times b$ matrix with entries $\geq0$, having row sums $K/a$ and column sums $K/b$. The model space is homogeneous precisely when one of these sums is $1$, in which case every allowed matrix has $K$ entries equal to $1$. Indeed, if both sums are at least $2$, reserve 2 units in each of 2 chosen rows and 2 chosen columns, and complete the remaining row and column sums by any integer matrix with entries $\geq0$, which is possible by pairing the remaining row and column slots. In the reserved $2\times2$ square we can add twice the identity matrix, twice the other permutation matrix, or their sum, and by the norm identity above, at least 2 of the resulting components have different dimensions. Thus, for these actions, a homogeneous height exists precisely when one of $a,b$ divides the other, and then height one is the only one, and is stationary.

For a general finite group, let $c$ be the number of conjugacy classes missed by the $A_i$. In dimension $K$, the character of a point of $X$ takes the value $K$ at the identity, and vanishes on the covered classes different from $\{1\}$. Thus the relevant data are the degrees $e_\alpha=\dim\alpha$ and the columns of the character table for the covered classes, which give a finite list of multiplicity vectors $n\geq0$. We first give some restrictions on that list, valid for any transitive compact action.

\begin{proposition}\label{prop:component-tests}
If $X$ is homogeneous, then its number $s$ of components is at most $2^c$, and their multiplicity vectors all have the same unordered list of positive entries. Also, the degrees of the irreducible representations occurring have the same greatest common divisor on all components. For stationarity we must moreover have $|\Gamma|\,|\,sK$, and all components must be simply connected. Conversely, if the multisets of pairs $(e_\alpha,n_\alpha)$ with $n_\alpha>0$ agree, then the components are diffeomorphic, and $X$ is homogeneous.
\end{proposition}

\begin{proof}
The lattice of virtual characters restricting to zero on all the $A_i$ has rank $c$. Indeed, the restrictions to the irreducible characters of each $A_i$ give an integer matrix, whose complex kernel is the space of class functions supported on the missed classes. The allowed vectors lie in a translate of this lattice, and if 2 of them are congruent modulo twice the lattice, their midpoint is again an allowed vector. The norm identity in the proof of Theorem~\ref{thm:finite-homogeneous-heights} then gives components of different dimensions. This proves the bound $s\leq2^c$, and the divisibility follows from Proposition~\ref{prop:finite-homogeneous}.

For an allowed vector $n$, let $H=\prod_{n_\alpha>0}U_{n_\alpha}$ be the stabilizer in $U_K$, and $M=U_K/H$. On the fundamental groups, the inclusion $H\subset U_K$ sends $(x_\alpha)$ to $\sum e_\alpha x_\alpha$, as one sees by taking determinants, so $\pi_1(M)$ is cyclic, of order the greatest common divisor of the degrees $e_\alpha$ with $n_\alpha>0$. If the average over the components is stationary, some component contains a representation with a trivial summand. Its degree gcd is one, so by homogeneity all components are simply connected.

For the multiplicities, let $a_j=\#\{\alpha|n_\alpha\geq j\}$, for $1\leq j\leq K$. The exact homotopy sequence of the fibration $H\to U_K\to M$ gives:
\[
 a_j=1+rank\,\pi_{2j}(M)-rank\,\pi_{2j-1}(M).
\]
Indeed, $U_l$ has one rational homotopy generator in each of the degrees $1,3,\ldots,2l-1$, and none in even degree, as follows inductively from the fibrations $U_{l-1}\to U_l\to S^{2l-1}$ and the rational homotopy of the odd spheres. Thus the 2 middle rational spaces of the exact sequence in degree $2j-1$ have dimensions $a_j$ and $1$, and for $j=1$ the sequence ends with $\pi_0(H)=0$. Taking successive differences of the numbers $a_j$ recovers the positive multiplicities. Finally, equality of the multisets of pairs allows us to conjugate the stabilizers inside $U_K$, by permuting the isotypic summands, and Proposition~\ref{prop:finite-homogeneous} applies.
\end{proof}

In small dimensions, the homeomorphism question can be decided for any finite group, by using 2 further invariants of the unitary quotients, namely the third homotopy group, and a quadratic form on the second homotopy group, coming from the Whitehead product.

\begin{proposition}\label{prop:small-components}
For a finite group dual, in an admissible dimension $K\leq6$, the model space is homogeneous precisely when the multisets of pairs $(e_\alpha,n_\alpha)$ with $n_\alpha>0$ agree, for all allowed vectors. Thus, in these dimensions, both homogeneity and the stationarity of the invariant probability are decided by the character table and the orbit subgroups.
\end{proposition}

\begin{proof}
We can assume $K\geq2$, the case $K=1$ being clear. The exact sequence for $H\to U_K\to M$ gives the following formula, where the greatest common divisor of the empty set is by definition $0$, and $\mathbb Z_0=\mathbb Z$:
\[
 \pi_3(M)=\mathbb Z_{gcd\{e_\alpha|n_\alpha\geq2\}}.
\]
Indeed, $\pi_2(H)=0$, and each factor $U_{n_\alpha}$ of size at least $2$ acts on $\pi_3(U_K)=\mathbb Z$ by multiplication by $e_\alpha$, because its embedding is the product of $e_\alpha$ conjugate block embeddings, each of which is an isomorphism on $\pi_3$, by the unitary sphere fibrations.

Assume now that all the positive multiplicities are $1$, let $b_1,\ldots,b_l$ be the degrees occurring, and $g$ their greatest common divisor. The stabilizer is then a torus, $\pi_3(M)=\mathbb Z$, and $\pi_2(M)$ identifies with the lattice $\Lambda=\{x\in\mathbb Z^l|\sum_ib_ix_i=0\}$. On this lattice the Whitehead product is given, up to a global sign, by the following integral quadratic form:
\[
 (x,y)\to\sum_ib_ix_iy_i.
\]
To see this, use the homotopy fiber sequence $M\to BT^l\to BU_K$. The top cell of $S^2\times S^2$ is attached to the wedge of the 2 spheres by the Whitehead product \cite{hatch}. Extend the torus data of $x,y$ over the product by using line bundles $L_i$ with first Chern classes $x_iu+y_iv$, where $u,v$ are the classes of the 2 spheres. The bundle $\oplus_iL_i^{\oplus b_i}$ is then trivial on the wedge, and its obstruction on the cell of dimension $4$ is its second Chern number, because $c_2$ evaluates to a generator on $\pi_4(BU_K)$. Since the first Chern class vanishes, this number is $-\sum_ib_ix_iy_i$, and the boundary isomorphism $\pi_4(BU_K)\to\pi_3(M)$ identifies this obstruction with the Whitehead product, up to sign.

The absolute value of the determinant of the restricted form is $K\prod_ib_i/g^2$. Indeed, extend a basis of $\Lambda$ to a unimodular basis of $\mathbb Z^l$ by using a vector pairing to $1$ with the primitive covector $w=(b_i/g)_i$. For the diagonal Gram matrix $D=diag(b_i)$, the determinant of the restriction is $\det(D)\,w^tD^{-1}w$, by the cofactor formula. Thus $\prod_ib_i$ is an invariant, for $K$ and $g$ fixed.

It remains to list the possible multisets of pairs with $\sum e_\alpha n_\alpha=K$, by partitioning $K$ into the summands $e_\alpha n_\alpha$. Up to $K=4$, the unordered multiplicities and the gcd of the degrees occurring distinguish them. For $K=5$ there are 3 collisions for these 2 invariants. With positive multiplicities $(1,1,1)$ the 2 lists of degrees are $(1,1,3)$ and $(1,2,2)$, and with $(1,1)$ they are $(1,4)$ and $(2,3)$, and the products of the degrees distinguish both pairs. With multiplicities $(1,2)$ the lists of degrees are, in that order, $(1,2)$ and $(3,1)$, and these are distinguished by $\pi_3$. This enumeration is also checked by the program \texttt{dual\_components.py}.

For $K=6$, the program \texttt{cohomology\_rings.py} shows that these invariants leave a single collision, between the degree lists $(1,1,3)$ and $(1,2,2)$, with positive multiplicities $(1,2,1)$ and $(2,1,1)$, in that order. Here $\pi_1$ and $\pi_3$ vanish, and we use instead the rational cohomology ring. In both cases the stabilizer $H$ has rank $4$, and the restrictions of the first 4 Chern classes of $U_6$ form a regular sequence in $H^*(BH,\mathbb Q)$, so by the theorem of Borel \cite{bor}, $H^*(M,\mathbb Q)$ is the tensor product of the algebra $A=H^*(BH,\mathbb Q)/(c_1,\ldots,c_6)$ with an exterior algebra on 2 generators, of degrees $9$ and $11$. The algebra $A$ has dimensions $1,2,3,3,2,1$ in degrees $0,2,\ldots,10$. Thus $H^2(M,\mathbb Q)=\mathbb Q^2$ and $H^{10}(M,\mathbb Q)=\mathbb Q$, and the map $l\to l^5$ is a binary quintic form, which is an invariant of the rational cohomology ring, up to linear changes of variables and scalars. In suitable bases, the program finds the following 2 forms:
\[
 (s-t)^2(44s^3+183s^2t+42st^2+t^3),\qquad st(s-2t)(s^2+6st-12t^2).
\]
The first form has a double root and the second one has 5 simple roots, so the 2 components are not homotopy equivalent, and Proposition~\ref{prop:component-tests} concludes.
\end{proof}

As an example, take $\Gamma=S_3$, with the 2 orbit subgroups generated by $(12)$ and $(23)$. In dimension $2$, the balanced representations are the standard representation, and the sum of the trivial and sign representations. Their unitary orbits have real dimensions $3$ and $2$, so the model space has no transitive compact group action. For the same group, consider instead the blocks generated by $(12)$ and $(123)$. These meet all conjugacy classes, and in dimension $6$ the model space is the orbit of $\lambda_{S_3}$.

\section{Exceptional finite heights}\label{sec:exceptional}

Theorem~\ref{thm:finite-homogeneous-heights} leaves open, when a conjugacy class is missed, finitely many exceptional heights. These can be studied with the character table, and for several classes of nonabelian groups the multiplicity test decides every height. The simplest situation is when $\Gamma$ has a single nonlinear irreducible representation, of degree $e>1$. With $b$ its multiplicity in a given solution, we have:
\[
 b=\frac{K-\sum_\alpha n_\alpha}{e-1}.
\]
If the unordered lists of multiplicities agree, this formula recovers the same $b$ on all components, and removing this entry, when positive, leaves the multiplicities of the linear constituents. Thus the pairs in Proposition~\ref{prop:component-tests} agree as well, and so, for these groups, homogeneity is equivalent to equality of the unordered lists of multiplicities. At a homogeneous height, stationarity is equivalent to $b=Ke/|\Gamma|$. Indeed, twisting by the linear characters permutes the allowed vectors, and acts transitively on the linear irreducibles, so their average multiplicities are all equal. Once the nonlinear multiplicity is correct, the dimension equation gives the regular average on the linear constituents too.

Another reduction uses the positions of the missed classes in the abelianization. Let $Q=\Gamma_{ab}$, let $N=[\Gamma,\Gamma]$, and let $B_i$ be the image of $A_i$ in $Q$.

\begin{theorem}\label{thm:abelian-reduction}
Assume that every missed conjugacy class is a whole coset of $N$. Then in dimension $K$, the nonlinear irreducible multiplicities are forced to be $Ke_\alpha/|\Gamma|$, and the linear multiplicity vectors are those of the representations of $Q$ of dimension $K/|N|$ which restrict to a multiple of the regular representation on each $B_i$. A point exists precisely when the forced multiplicities are integers and such a representation of $Q$ exists. At every admissible dimension, the model space is homogeneous precisely when the linear multiplicity vectors agree up to permutation, and then its invariant probability is stationary.
\end{theorem}

\begin{proof}
A conjugacy class is contained in a coset of $N$, and it fills that coset precisely when its centralizer has order $|Q|$. By column orthogonality, the squared absolute values of its column of the character table sum to that order, and the linear characters already contribute $|Q|$. Thus our assumption means that all nonlinear characters vanish on every missed class.

Subtract $(K/|\Gamma|)\lambda_\Gamma$ from a balanced character. The difference is supported on the missed classes, so it is orthogonal to every nonlinear irreducible character, and this gives the multiplicities in the statement. The linear part has dimension $K|Q|/|\Gamma|=K/|N|$. More explicitly, its character factors through $Q$, and the prescribed nonlinear part has the following character:
\[
 \chi_{nonlin}(g)=K\delta_{g,1}-\frac{K}{|N|}1_{g\in N}.
\]
The total trace condition on $A_i-\{1\}$ is automatic on $A_i\cap N$, and requires the linear part to vanish on $B_i-\{1\}$. This proves both directions of the description, and if $Q$ is trivial the remaining condition only concerns the dimension. By Proposition~\ref{prop:component-tests}, homogeneous components have the same unordered positive multiplicities, and removing the fixed nonlinear entries leaves the same unordered linear multiplicities, which conversely allow us to conjugate the stabilizers. As before all components have equal mass, and tensoring with the characters of $Q$ gives equal average multiplicities on the linear part, while the fixed nonlinear part already has the regular multiplicities.
\end{proof}

As an illustration, consider the Heisenberg group of upper triangular unipotent $3\times3$ matrices over the finite field $\mathbb F_q$. Its quotient by the center is $\mathbb F_q^2$, parametrized by the 2 entries just above the diagonal, and we take as $A_1,A_2$ the inverse images of the coordinate axes. These are abelian of order $q^2$, they generate the group, and they contain the center. For a nonzero pair $(a,b)$ in the quotient, the commutators with $(x,y)$ fill the center, because $ay-bx$ runs over $\mathbb F_q$. Thus each noncentral conjugacy class is a whole central coset, and Theorem~\ref{thm:abelian-reduction} applies. For each nontrivial additive character $\psi$ of the center there is an irreducible representation of degree $q$ on $l^2(\mathbb F_q)$, given by translations and by multiplications with $\psi(bx)$. It is irreducible, because the diagonal multipliers separate the basis lines, and the translations act transitively on them. The $q-1$ such representations have distinct central characters, and together with the $q^2$ linear characters, they exhaust the sum of squares of the degrees. In dimension $K=mq^2$ each nonlinear multiplicity is therefore $m$, and the remaining multiplicities form a $q\times q$ matrix with row and column sums $m$. By the computation for $A\times B$ above, height one is the only homogeneous height, and it is stationary. At this height there are $q!$ components, indexed by the permutation matrices.

When a single conjugacy class is missed, the allowed multiplicity vectors in any dimension form an arithmetic progression, indexed by an interval of integers. This makes some nonabelian cases as explicit as the abelian flag criterion.

\begin{theorem}\label{thm:one-missed}
Assume that only the class of $g$ is missed, and let $z_\alpha=\chi_\alpha(g)$ and $t=K/|\Gamma|$. In dimension $K>0$, there are points precisely when $t(e-z)$ is integral, and in this case the allowed multiplicity vectors are $n(j)=t(e-z)+jz$, with $0\leq j\leq J$, where $J$ is the minimum of the integer parts of the numbers $t(e_\alpha-z_\alpha)/(-z_\alpha)$, over the indices with $z_\alpha<0$. For $J=0$ the space is homogeneous, and its invariant probability is not stationary. For $J\geq2$ the space is not homogeneous. For $J=1$ homogeneity requires $K=|\Gamma|/2$, and in this dimension homogeneity implies stationarity.
\end{theorem}

\begin{proof}
Every generator of $\langle g\rangle$ also has a missed class, because a subgroup containing a generator contains $g$, up to conjugacy, so all generators of $\langle g\rangle$ are conjugate. The Galois conjugation of the character values at $g$ therefore fixes them, so $z$ is an integer vector. Character orthogonality gives $\langle e,z\rangle=0$, because the regular character vanishes at $g$, and $z$ has a negative entry, because $z_{triv}=1$. By column orthogonality, $z$ represents a virtual character supported on the class of $g$, so every allowed vector has the form $te+uz$, and its trivial multiplicity is $j=t+u$, which gives the formula. Since $|z_\alpha|\leq e_\alpha$, the vector at $j=0$ has entries $\geq0$, and subtracting $jz$ from an integral solution shows that this vector is integral as well. Conversely, an integral vector at $j=0$ is already a solution, and the conditions $n(j)\geq0$ give exactly the stated interval.

A single solution at $j=0$ has no trivial summand, so it cannot be stationary, and 3 consecutive solutions give components of different dimensions. For 2 solutions, the squared norm is $t^2||e||^2+(j-t)^2||z||^2$, and the 2 dimensions agree only at $t=1/2$, where the average multiplicity vector is $e/2$, and equal weights give the Haar trace.
\end{proof}

In the case where the missed class consists of involutions, we can say exactly when the exceptional case $J=1$ is homogeneous. The answer involves the abelianization $\Gamma_{ab}$, the quotient by the commutator subgroup.

\begin{theorem}\label{thm:one-missed-involution}
Assume that only the class of an involution $g$ is missed. The model space is then homogeneous with stationary invariant probability precisely when $K=|\Gamma|/2$, and $g$ has nontrivial image in $\Gamma_{ab}$. Thus the homogeneous model spaces are the single components, and the stationary spaces just described.
\end{theorem}

\begin{proof}
At $t=1/2$, the vectors $(e-z)/2$ and $(e+z)/2$ are integral, because their entries count the eigenvalues $-1$ and $1$ of $g$. If $g$ survives in the abelianization, choose a linear character $\xi$ with $\xi(g)=-1$. Its coordinate forces $j\leq1$, and tensoring with $\xi$ exchanges the 2 components. Conversely, assume that $g$ dies in the abelianization. Every determinant character then takes the value $1$ at $g$, so the eigenspace for $-1$ has even dimension in every irreducible representation. Thus all entries of $(e-z)/2$ are even, while $(e+z)/2$ has trivial multiplicity $1$, and Proposition~\ref{prop:component-tests} separates the components. This proves necessity, even for transitive actions which have nothing to do with the matrix coordinates. The last assertion follows from Theorem~\ref{thm:one-missed}.
\end{proof}

More generally, the 2-component case at $K=|\Gamma|/2$ requires $g$ to have order a power of $2$. Indeed, $e-z$ must be even, so every character takes congruent values at $1$ and $g$ modulo $2$. Apply this to all the exterior powers of the regular representation. With $b$ the order of $g$, the characteristic polynomial of $g$ in the regular representation is $(T^b-1)^{|\Gamma|/b}$, and it must agree modulo $2$ with $(T-1)^{|\Gamma|}$, and in characteristic $2$ any odd divisor of $b$ greater than $1$ gives a root different from $1$. Conversely, if $g$ has order $2^a$, reduce its eigenvalues modulo a prime above $2$ in $\mathbb Z[e^{2\pi i/2^a}]$. Every eigenvalue then reduces to $1$ in characteristic $2$, and since $z_\alpha$ is a rational integer, this gives $z_\alpha=e_\alpha$ modulo $2$ for all $\alpha$, which is the integrality at half dimension. If moreover a linear character detects $g$, its value there is $-1$, by rationality, and the same twisting argument gives exactly 2 homeomorphic components, and stationarity.

For example, in the dihedral group of order $2l$ with $l\geq4$ even, take the rotation subgroup and a reflection subgroup as orbit blocks. The other class of reflections is missed, and survives in the abelianization. Here $d=l$, so height one is homogeneous and stationary, and all higher heights are inhomogeneous. In the alternating group $A_5$, take instead all cyclic subgroups of orders $3$ and $5$. The only missed class consists of involutions, all of which die in the abelianization. With the irreducible degrees $(1,3,3,4,5)$, its column of the character table is $(1,-1,-1,0,1)$. Thus $K=15m$ gives $t=m/4$ and $J=m$, and even at height one the 2 components have different dimensions. These character computations are also checked by the program \texttt{dual\_components.py}.

Twisting by characters gives another natural compact group action on the model space. Let $D=\widehat{\Gamma_{ab}}$ be the group of linear unitary characters, which is finite, because the finite subgroups $A_i$ generate $\Gamma$. Twisting by a character permutes the characters inside each regular block, so it preserves the balance, and it commutes with the action of $L$. We denote by $\Gamma'=[\Gamma,\Gamma]$ the commutator subgroup.

\begin{proposition}\label{prop:character-twists}
The group $L\times D$ acts transitively on $X$ with stationary invariant probability precisely when $\Gamma$ is finite, the unitary equivalence classes in $X$ form a single nonempty $D$-orbit, and one of their representatives restricts to a multiple of $\lambda_{\Gamma'}$ on $\Gamma'$.
\end{proposition}

\begin{proof}
Twisting by characters does not change the value of a commutator. For the invariant probability on a transitive $L\times D$-orbit, average first over $L$, then over $D$. If the partition of Lemma~\ref{lem:block-partition} has 2 parts, the commutator computation in the proof of Theorem~\ref{thm:block-stationary} still gives $-1/(K^2-1)$, which excludes stationarity. Hence $L$ is the group of simultaneous conjugations, and the unitary equivalence classes form one $D$-orbit. For a representative $\rho$, averaging over this orbit gives:
\[
 \frac{1}{|D|}\sum_{\chi\in D}\chi(g)tr(\rho(g))=1_{g\in\Gamma'}tr(\rho(g)).
\]
Here we used character orthogonality on the finite abelianization. If this average is $\delta_{g,1}$, the images of the group elements in the direct sum of the twists of $\rho$ are orthonormal, for the normalized Hilbert--Schmidt scalar product, so $\Gamma$ is finite, and on $\Gamma'$ the formula gives the normalized regular character.

Conversely, if the classes form one $D$-orbit, simultaneous conjugations and twists already act transitively. The connected group $L$ preserves each of the finitely many conjugacy orbits, by Proposition~\ref{prop:finite-homogeneous} and its proof. The trace is constant on each orbit, the transitive twists give the above average, and the restriction condition makes it $\delta_{g,1}$.
\end{proof}

For $\Gamma=\mathbb Z_2^2$ with its 2 generator blocks in dimension $2$, the commuting traceless involutions satisfy $B=\pm A$, so $X=P^1(\mathbb C)\times\{+,-\}$. Simultaneous conjugation is transitive on each sphere, and twisting the second generator by a sign exchanges the 2 spheres. The invariant probability gives mass $1/2$ to each sphere, and is stationary, although $K=2<|\Gamma|$. Stationary mixtures on finite unions of unitary orbits also appear in \cite{qflat}.

\section{Generalized dihedral groups}\label{sec:dihedral}

We now turn to infinite groups. By Theorem~\ref{thm:dual-heights}, stationarity at some height requires $\Gamma$ to be virtually abelian, and the simplest such groups, beyond the abelian ones, are the generalized dihedral groups $A\rtimes\mathbb Z_2$, with the generator of $\mathbb Z_2$ acting by inversion. For those associated to free abelian groups there is a complete answer, valid at all heights, and for all faithful actions of their duals. The result is that the infinite dihedral group, studied in Section~\ref{sec:free}, is the only case where homogeneity holds.

\begin{theorem}\label{thm:dihedral-rank}
Let $\Gamma_r=\mathbb Z^r\rtimes\mathbb Z_2$, with $r\geq1$, and with the involution acting by inversion. For any faithful action of $\widehat\Gamma_r$ on a finite set, and at any height, the model space has a transitive compact group action with stationary invariant probability if $r=1$, and has no transitive action by homeomorphisms if $r\geq2$.
\end{theorem}

\begin{proof}
Let $A=\mathbb Z^r$. Every nontrivial finite subgroup of $\Gamma_r$ has order $2$, and is generated by a reflection, that is, by an element of the coset $As$. Indeed, $A$ is torsion-free, and the product of 2 distinct reflections is a nontrivial translation. Thus $K=2m$, and the balance conditions require zero trace on the marked reflections. Fix one of them, $s$, so that the others are of the form $as$, with $a\in A$. By faithfulness, these translations $a$ generate $A$.

For $r=1$, the marked reflections represent both parity classes in the infinite dihedral group, because their exponent differences generate $\mathbb Z$, and all reflections of a given parity are conjugate. Thus the model space is the product of 2 Grassmannians of $m$-planes in $\mathbb C^{2m}$, parametrizing the traceless involutions $R,S$ attached to the 2 standard generators. Endow it with the invariant probability of 2 independent unitary groups. For $V=RS$, consider the expected empirical distribution of the absolute eigenangles $|\arg\lambda|\in[0,\pi]$, eigenvalues being counted with multiplicity. This distribution has no atoms, because for each fixed angle, the eigenvalue condition is a proper real analytic zero set on the connected product. To see that it is proper, take $m$ copies of a pair of planar reflections whose product has any other given angle. The same examples, together with the continuity of the eigenvalues, show that every open interval has positive mass. Thus the distribution function $F$ gives an increasing homeomorphism $f=\pi F$ of $[0,\pi]$.

Now extend $f$ to the circle by $\phi(e^{\pm i\theta})=e^{\pm if(\theta)}$. Continuous functional calculus gives the following map, which is a homeomorphism of the model space:
\[
 (R,S)\to(R,R\phi(RS)).
\]
Indeed, $RVR=V^*$, and $\phi$ commutes with complex conjugation, so $R\phi(V)$ is a self-adjoint involution, and its signature is unchanged, as one sees by interpolating between the identity function and $f$ on the angle interval. The inverse map uses $f^{-1}$. After this change, the expected distribution of the absolute eigenangles is uniform, and since $V$ and $V^*$ are conjugate, this gives zero mean normalized trace for all nonzero powers of $V$. The reflections already have trace zero, so conjugating the transitive product action by this homeomorphism produces a stationary invariant probability. This is the same procedure as for $\mathbb Z_2*\mathbb Z_2$ in Section~\ref{sec:free}, now in all dimensions.

For $r\geq2$, consider first $K=2$, near the representation which is trivial on $A$, with $s$ a traceless involution. The choice of $s$ gives a smooth factor of dimension $2$, because $s$ is locally unitarily conjugate to $S=diag(1,-1)$, with a continuous choice of basis. Write the images of a basis of $A$ as $\exp(iH_j)$, with small Hermitian logarithms. Commutation and inversion are then equivalent to $[H_j,H_k]=0$ and $SH_jS=-H_j$, and so we have:
\[
 H_j=\begin{pmatrix}0&z_j\\ \bar z_j&0\end{pmatrix},\qquad Im(z_j\bar z_k)=0.
\]
All marked reflections are traceless here. In fact, for each real linear combination $H$ of the matrices $H_j$, the involution $\exp(iH)S$ is conjugate to $S$ by $\exp(iH/2)$. Thus the local transverse space is the cone of real $2\times r$ matrices of rank at most one, with columns $(Re(z_j),Im(z_j))$.

Away from its vertex this cone is a manifold of dimension $r+1$. Its link is $(S^1\times S^{r-1})/\{(u,v)\sim(-u,-v)\}$, as one sees by writing a rank one matrix of norm one as $uv^t$. This link has nonzero first rational homology. Indeed, it maps to the circle by $(u,v)\to u^2$, and the paths from $u$ to $-u$ along a half circle and from $v$ to $-v$ give a loop projecting with degree one. Since $r\geq2$, this first homology lies below the dimension $r$ of the link. Thus the cone has nonzero local homology in degree $2$ at the vertex, below its dimension $r+1$. Taking a product with a Euclidean factor shifts the local homology by the dimension of the factor, so the vertex and the nearby regular points have different local topology.

In dimension $2m$, take the above representation of dimension $2$, together with $m-1$ pairwise inequivalent representations of dimension $2$, in which a fixed basis element of $A$ has 2 distinct conjugate nonreal eigenvalues. Choose these pairs disjoint, and away from $1$. In a neighborhood, the spectral projections for small disjoint arcs around the pairs and around $1$ give a continuous decomposition into invariant planes, because the translations commute, and $s$ exchanges the conjugate spectral arcs. The choices of an ordered decomposition give a smooth flag factor, and admit local orthonormal frames. On a nonreal pair, fixing one of the 2 arcs labels an eigenline, all translations act on the 2 lines by inverse characters, and $s$ exchanges the lines up to a phase. These give smooth local parameters, and all reflections there have trace zero. Thus on the remaining plane the balance conditions hold exactly, and conversely, the direct sum of these local representations on any such decomposition gives every nearby point. We conclude that the local model is the product of the same rank one cone with a smooth factor. Its regular and singular points exclude transitivity, at every height.
\end{proof}

Let us now add torsion. For a finitely generated abelian group $A$, consider the group $\Gamma=A\rtimes\langle s\rangle$, with $s$ of order $2$ acting by inversion, and call the elements of $As$ reflections. When $A$ has torsion, there can be orbit subgroups inside $A$ as well, so we must specify the action, and we restrict attention to the reflection orbit subgroups.

\begin{theorem}\label{thm:dihedral-torsion}
Write $A=\mathbb Z^r\times T$, with $T$ finite. Assume that each nontrivial orbit subgroup is generated by a reflection, and that the action of $\widehat\Gamma$ is faithful. The homogeneous heights are then as follows:
\begin{enumerate}
\item All heights, if $r\leq1$ and $T=1$.

\item Height one only, if $r\leq1$ and $T\neq1$ has exponent $2$.

\item No heights, in all other cases.
\end{enumerate}
Moreover, at each homogeneous height, there is a transitive compact action whose invariant probability is stationary.
\end{theorem}

\begin{proof}
Choose one marked reflection as $s$, so that the differences of the marked reflections generate $A$. At every height $m$, the set of points which are trivial on $T$ is open and closed, because the spectra on the finite subgroup are discrete, and it is the model space for the projected action of $\mathbb Z^r\rtimes\mathbb Z_2$. For $r\geq2$ this set already contains points of different local types, by Theorem~\ref{thm:dihedral-rank}. For $r=1$ it is a connected, simply connected product of 2 Grassmannians. For $r=0$ it is the Grassmannian of $m$-planes in dimension $2m$, and each point has the Haar trace of $\mathbb Z_2$. This settles the case $T=1$.

Assume now that $T$ has a character $\tau\neq\bar\tau$. For $r=0$, compare $m$ copies of the sum of the trivial and reflection parity characters with $m$ copies of $Ind_T^\Gamma\tau$. The latter representation, of dimension $2$, is irreducible, because $s$ exchanges distinct characters, and each reflection has trace zero. The 2 conjugacy orbits have dimensions $2m^2$ and $3m^2$, so homogeneity fails. For $r=1$, consider the set of points where $T$ has only the 2 characters $\tau,\bar\tau$, each with multiplicity $m$, which is open and closed. Choose the $\tau$-plane $E\subset\mathbb C^{2m}$, a unitary $E\to E^\perp$ giving $s$, and any unitary on $E$ giving a generator of $\mathbb Z$. The action on $E^\perp$ is then determined by the inversion. These data describe the whole set, because every reflection exchanges the 2 planes, and this set is connected, being a bundle over a Grassmannian with connected fiber. The determinant of the translation on $E$ defines a map to the circle, having a loop of degree one, obtained by rotating a single eigenline while keeping $E$ and $s$ fixed. Thus this component cannot be mapped onto the simply connected component trivial on $T$.

It remains to consider the case $T\neq1$ of exponent $2$, with $r\leq1$. Then $T$ is central, and in dimension $2$ it must act by scalars at every point. Otherwise, 2 distinct characters of $T$ would split the representation into 2 lines, and the quotient of their characters of $\Gamma$ would take the value $-1$ on every marked reflection. It would therefore be trivial on their differences, which generate $A$, contradicting the distinctness on $T$. Thus the components at height one are copies of the space for $T=1$, indexed by $\widehat T$. The balance conditions on each copy are the same, because the characters of $T$ only multiply the reflections by signs. For $r=1$ the projected action contains both parity classes, by faithfulness, and for $r=0$ it contains the one reflection. Translation of the finite index set, together with a stationary transitive action on one copy, gives the asserted action. The average trace on $T$ is its regular trace, by character orthogonality, and $\Gamma$ is the product of $T$ with the group for $T=1$.

For $m\geq2$ and $r=0$, let $V$ be the sum of the trivial and reflection parity characters, and compare $mV$ with $(m-1)V\oplus(\tau\otimes V)$, for a nontrivial character $\tau$ of $T$, extended trivially on $s$. The squared norms of the multiplicity vectors are $2m^2$ and $2(m-1)^2+2$, so the components have different dimensions. For $r=1$, prescribe 2 distinct characters of $T$ on planes of dimensions $2$ and $2m-2$, and in each plane prescribe zero trace for $s$ and for $us$, with $u$ a generator of $\mathbb Z$. These conditions are open and closed, because the dimensions and the signatures of the 2 involutions are locally constant, and they imply the balance on every marked reflection. The resulting connected component is a bundle over $Gr_2(\mathbb C^{2m})$, whose fiber is the product of 2 copies of $Gr_1(\mathbb C^2)$ and 2 copies of $Gr_{m-1}(\mathbb C^{2m-2})$, with charts coming from local frames. Each Grassmannian is simply connected with second homotopy group $\mathbb Z$, and the base has $\pi_3=0$, by the fibration $U_2\times U_{2m-2}\to U_{2m}\to Gr_2(\mathbb C^{2m})$. The exact sequence gives rank $5$ for the second homotopy group of this component, while the component trivial on $T$ has rank $2$. This excludes all higher heights.
\end{proof}

For reflection actions, a stationary probability nevertheless exists at every height, in all cases of Theorem~\ref{thm:dihedral-torsion}. Indeed, take $Ind_A^\Gamma\chi$ in dimension $2$, and integrate over $\chi\in\widehat A$. All reflections have trace zero, and on $a\in A$ the normalized character is $(\chi(a)+\overline{\chi(a)})/2$, whose average is $\delta_{a,1}$. Direct sums of such representations give the higher heights. Thus the obstruction concerns homogeneity alone, not the existence of stationary measures.

\section{The infinite dihedral quotient}\label{sec:infinite}

We now show that the phenomenon in Theorem~\ref{thm:dihedral-rank} is general: for an infinite group, homogeneity together with stationarity forces the presence of an infinite dihedral quotient. The obstruction is independent of the action, and comes from the following basic remark. For a finite subgroup $B$ of a finitely generated group, the multiplicities of a representation restricted to $B$ are locally constant, in each fixed dimension, as one sees by using the scalar product of characters on $B$. In particular, for group duals, the balance conditions select an open and closed subset of the full unitary representation space. This allows us to pass a singularity through a finite normal subgroup.

The spaces of irreducible representations of crystallographic groups, up to unitary equivalence, were studied by Ramras \cite{ramras}. Here we keep the bases, and study instead the local topology at a reducible representation. We perform the computation for an arbitrary finite group of linear symmetries. Let a nontrivial finite group $P$ of order $b$ act faithfully and orthogonally on a real space $V$ of dimension $r\geq2$. On $\mathbb C[P]$ consider the left regular representation, and let $Y$ be the space of $P$-equivariant linear maps $V^*\to Herm(\mathbb C[P])$ having commuting image. Their joint weights are points of $V$.

\begin{lemma}\label{lem:regular-cone}
At zero, the space $Y$ is not locally Euclidean, even after taking a product with a Euclidean space. However, $Y$ has manifold points arbitrarily close to zero.
\end{lemma}

\begin{proof}
Let $C$ be the unitary centralizer of the left regular representation, so that $C=\prod_{\alpha\in Irr(P)}U_{\dim\alpha}$ has dimension $b$. For $x\in V$ define a diagonal tuple $D_x$, by giving the basis vector indexed by $p$ the weight $px$. Let $U\subset Y$ be the set of tuples having a weight with trivial stabilizer. Such an orbit of weights already fills dimension $b$, so each weight has multiplicity one, and choosing a unit eigenvector together with its translates shows that every such tuple is $C$-conjugate to some $D_x$, with centralizer $\mathbb T$ inside $C$. Thus $U$ is open and smooth, of dimension $D=r+b-1$. More explicitly, on the free locus in $V$, its parameters are the pairs $(x,c\mathbb T)$ modulo $P$, acting by changing the chosen weight and by right regular translations in $C$, and the separated weight lines, together with a unit eigenvector on one of them, give the inverse charts.

The free locus in $V$ is dense. By compactness of $C$, and since the maximal weight norm of $D_x$ is $||x||$, the closure of $U$ consists of the $C$-conjugates of all the tuples $D_x$. Assume that $x$ has a nontrivial stabilizer $H$. Its weight space in $D_x$ is a regular $H$-module, and a commuting unitary there extends uniquely by translation to the other weight spaces precisely when it commutes with $H$. Thus the stabilizer inside $C$ has dimension $|H|$, and the part of the frontier with stabilizer $H$ has dimension at most $\dim V^H+b-|H|\leq D-2$. Here faithfulness gives $\dim V^H\leq r-1$, and there are finitely many possible $H$.

If some such $x$ is nonzero, split the regular $H$-module at $x$ into its constant line and its orthogonal complement, and translate this splitting to the other weight spaces. This gives 2 nonzero invariant summands for both the tuple and $P$. Scale the tuple on these summands by different positive constants. Its weights now have 2 different norms, so the resulting tuple is outside $\overline U$, and rescaling produces such points arbitrarily close to zero, as well as points of $U$. On the other hand, a Euclidean neighborhood of zero would have dimension $D$, and would be separated by the frontier of $U$, which is a closed semialgebraic set of dimension at most $D-2$. But a closed subset of covering dimension at most $D-2$ cannot separate an open ball of dimension $D$, by Alexander duality with compact supports, and for the semialgebraic frontier, its dimension bounds its covering dimension in any such chart. The same argument applies after a product with a Euclidean space, because both dimensions increase by the dimension of that space.

In the remaining case, $P$ acts freely on the unit sphere of $V$. Every tuple different from zero has a nonzero weight, and so belongs to $U$. The link of zero is then $(S^{r-1}\times C/\mathbb T)/P$, with the finite free action described above, and its first rational cohomology is nonzero. Indeed, $C/\mathbb T$ has first Betti number $|Irr(P)|-1>0$, by the circle fibration, the translations in this connected group act trivially on cohomology, and these invariant classes descend under the finite covering, by transfer. The link has dimension $r+b-2\geq2$, so its first homology gives nonzero local homology at zero, strictly below the dimension of the manifold part. Euclidean factors only shift the degrees of the local homology, and this proves the lemma in both cases.
\end{proof}

Here is now our main obstruction for infinite groups. The idea is to deform a balanced representation, keeping it balanced, until a block carrying the regular representation of the point group $P$ appears, and then to use Lemma~\ref{lem:regular-cone}, in order to find both manifold points and nonmanifold points in the same model space.

\begin{theorem}\label{thm:rank-obstruction}
Assume that $G=\widehat\Gamma$ acts faithfully, with $\Gamma$ infinite. If the model space $X_G(m)$ is homogeneous, and has a stationary probability, then $\Gamma$ has a finite normal subgroup with infinite dihedral quotient.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:dual-heights} the group $\Gamma$ is virtually abelian. Choose a normal free abelian subgroup $B$ of finite index and rank $r\geq1$. We first realize a quotient of $\Gamma$ as a group of affine isometries of $E=B\otimes_\mathbb Z\mathbb R$. Let $Q=\Gamma/B$, choose a section mapping the identity to the identity, and let $c(p,q)\in B$ be the corresponding additive factor set, with $Q$ acting on $B$ by conjugation. Consider the following averages:
\[
 v_p=\frac{1}{|Q|}\sum_{q\in Q}c(p,q).
\]
The cocycle identity gives $c(p,q)=v_p+pv_q-v_{pq}$, so sending an element $a$ times the representative of $p$ to the affine map $x\to a+v_p+px$ defines a homomorphism, extending the translations on $B$. Its kernel $F$ is finite, because it intersects $B$ trivially. Choose a $Q$-invariant scalar product. The image $D=\Gamma/F$ has a full translation lattice $A$, containing $B$ with finite index, and its linear parts form a finite group $P=D/A$, acting faithfully on $E$. This group is nontrivial, because $D$ is generated by elements of finite order, and a lattice of positive rank cannot be generated in this way.

Assume that $r\geq2$, and that a probability on the model space is stationary. Let $p_F=|F|^{-1}\sum_{f\in F}f$, which is a central projection. At each representation $\rho$, the subspace $W=\rho(p_F)\mathbb C^K$ carries a representation of $D$. Restrict it to $A$, and give each joint character a mass equal to its multiplicity, divided by $K$. The average of this distribution is $1/|F|$ times the Haar probability on the dual torus, because its Fourier coefficient at $a\in A$ is the Haar trace of $p_F\widetilde a$, for any lift $\widetilde a$, which is $\delta_{a,0}/|F|$. The nonfree $P$-orbits have Haar measure zero, because they belong to the finite union of proper closed fixed subgroups. Thus, by positivity, there is a point with $W\neq0$ at which all characters on $W$ have trivial stabilizers.

Each free orbit contributes copies of $Ind_A^D\chi$, as one sees by choosing a basis for its $\chi$-space, and translating its vectors by coset representatives. For each copy, the induced matrices depend continuously on $\chi$, on the whole torus, including at the trivial character. We can therefore separate the copies on disjoint free orbits, and then move one character to the identity, while keeping the other orbits disjoint from it. The resulting block at the identity carries the regular representation of $P$, inflated to $D$. During this deformation, all the restrictions to finite subgroups have locally constant multiplicities, so the representations stay in the model space.

We describe now the neighborhood of this block in the full representation space of $D$. The images of a basis of the lattice are commuting unitaries with weights near the identity, and their small Hermitian logarithms extend the action of the lattice to a representation $T$ of $E$, by exponentiation. This extension is covariant under the linear parts of $D$, because the unique local logarithm on the dual torus near the identity is $P$-equivariant there, on an invariant neighborhood. For $d\in D$, let $v(d)\in E$ be its translation vector and $p(d)\in P$ its linear part. The matrices $T(-v(d))\rho(d)$ form a representation of $P$, by covariance and by $v(de)=v(d)+p(d)v(e)$. Conversely, $T(v(d))S(p(d))$ recovers $\rho(d)$ from the commuting logarithms and the representation $S$ of the finite group. At the central point $S$ is regular, and it stays in its unitary orbit locally. Thus, by choosing local bases in this orbit, the neighborhood identifies with the product of a smooth factor and the germ at zero of the space $Y$ in Lemma~\ref{lem:regular-cone}, with $V=E^*$.

This local obstruction persists in the original matrix dimension. The projection $\rho(p_F)$ varies continuously and has locally constant rank, and local frames separate the choice of $W$ as a Grassmannian factor, with independent representations on $W$ and $W^\perp$. On $W$, the separated spectral clusters for $A$ give invariant blocks, and another local flag factor. The other free orbits are manifold points, as one sees by choosing one weight line and its translates, the parameters being the free character, and a unitary basis modulo scalars and the finite change of orbit representative. On $W^\perp$, we can choose a manifold point in an open stratum, arbitrarily close to the given complementary representation, keeping its finite restriction multiplicities unchanged, because the union of the relatively open manifold strata is dense, by real semialgebraic stratification, as in Lemma~\ref{lem:finite-witness}. All these deformations preserve the balance, because the rank conditions are locally constant on the representation space. We have therefore found, in the same model space, a manifold point, and a point which is not a manifold point even after including all the smooth factors. Thus the space is not homogeneous.

We are left with the case $r=1$. Then $P$ is the nontrivial subgroup of $O_1$, $A$ is infinite cyclic, and each lift of the linear part $-1$ is a reflection of the real line. Thus $D$ is the infinite dihedral group, as claimed.
\end{proof}

For the remaining infinite groups, the measure question can be decided, once the model space is known to be homogeneous. Let $q:\Gamma\to D_\infty$ be the quotient map, $F$ its finite kernel, and $P_1,P_2$ the inverse images of the 2 generating reflection subgroups. These are finite, and $\Gamma=P_1*_FP_2$ is an amalgamated free product. Indeed, $P_1,P_2$ generate $\Gamma$, and any reduced alternating word outside $F$ projects to a nontrivial reduced word of $\mathbb Z_2*\mathbb Z_2$. Every finite orbit subgroup is conjugate into one of the $P_i$, as one sees from its image in $D_\infty$.

\begin{proposition}\label{prop:virtually-cyclic-measure}
Fix an admissible dimension $K$, and an infinite cyclic normal subgroup $\langle u\rangle\subset\Gamma$ of finite index. The components of $X$ are indexed by the pairs of unitary types on $P_1,P_2$ which agree on $F$, and satisfy the restriction conditions. Assume that $X$ has a transitive compact group action, and has $s$ components. Then $X$ has such an action with stationary invariant probability precisely when the following 2 conditions hold:
\begin{enumerate}
\item The direct sum of the restrictions to $F$, one from each component, is a multiple of $\lambda_F$.

\item Each component contains a representation $\rho$ for which $\rho(u)$ has neither $1$ nor $-1$ as an eigenvalue.
\end{enumerate}
\end{proposition}

\begin{proof}
Fix representatives $\alpha,\beta$ of the 2 types, having a common restriction to $F$, and let $C_F,C_1,C_2$ be the unitary centralizers of this restriction, of $\alpha$, and of $\beta$. All representations of the given types are of the following form, with $v\in U_K$ and $h\in C_F$:
\[
 \rho=(v\alpha v^*,vh\beta h^*v^*).
\]
Thus the space of these pairs is the quotient of $U_K\times C_F$ by the relation $(v,h)\sim(vp,p^{-1}hq)$, with $p\in C_1$ and $q\in C_2$. This compact group action on the parameters is free, and the quotient is a compact connected real analytic manifold. The evaluation map is a homeomorphism from this quotient onto the corresponding representation space, by the parametrization and by compactness. The centralizers are products of unitary groups, hence connected, and there are finitely many possible pairs of types, which proves the assertion on the components. In particular, the condition $\det(\rho(u)^2-1)\neq0$ is an analytic open condition, which is dense in a component as soon as it holds somewhere, and it can be tested by using the parameter $h\in C_F$ alone, because simultaneous conjugation preserves the eigenvalues.

Under a transitive compact action, the components have equal mass, and the character on $F$ is constant on each component, which gives the necessity of (1). For a stationary probability, the expected normalized eigenvalue distribution of $\rho(u)$ is the Haar measure of the circle, as one sees from its Fourier coefficients, so almost every point avoids the eigenvalues $\pm1$. The invariant probability has full support, which gives the necessity of (2).

Conversely, let $B$ be the inverse image of the translations of $D_\infty$, and $l:B\to\mathbb Z$ the exponent homomorphism of the translations. The normal cyclic subgroup can be obtained as the normal core of a cyclic subgroup of finite index, and its generator projects to a nonzero translation. Conjugation on it is trivial for the elements of $B$, and is the inversion for the elements outside $B$, as one sees by projecting to $D_\infty$. At a point satisfying (2), split the space into the spectral subspaces of $\rho(u)$ for the upper and lower open half circles. These subspaces are preserved by $B$, and exchanged by a fixed element $s_0\notin B$. For $z\in\mathbb T$, multiply $\rho(b)$ on these 2 subspaces by $z^{l(b)}$ and $z^{-l(b)}$, for each $b\in B$, and keep $\rho(s_0)$ unchanged. This defines a representation, because conjugation by $s_0$ reverses $l$, and $s_0^2\in F$, its image in $D_\infty$ being a reflection. This deformation stays in the same component, fixes the restriction to $F$, and is continuous on the open set in (2), as a function of the initial point and of $z$.

In each component, choose a probability on this open dense set, having full support in the component. Average the deformations over $z$ with respect to the Haar measure, and give each component mass $1/s$. The resulting measure is stationary: on $B-F$ the nonzero exponents integrate to zero, on $\Gamma-B$ the matrices exchange the 2 subspaces and have trace zero, and on $F$ condition (1) gives the regular trace. This measure has full support, by continuity at $z=1$, and it has no atoms, because $l(u)\neq0$, and for each initial point, fixing the deformed image of $u$ allows only finitely many values of $z$.

Finally, start with any transitive compact action on $X$. Its invariant probability and the measure constructed above have equal component weights, and are nonatomic with full support on each component, which has positive dimension, by condition (2) and the above deformation. By the theorem of von Neumann, Oxtoby and Ulam on compact connected manifolds, in the form of Fathi \cite{fathi}, a homeomorphism of each component transports the first normalized measure to the second. Combining these homeomorphisms, and conjugating the compact action by them, gives the result.
\end{proof}

Summarizing, Theorems~\ref{thm:finite-homogeneous-heights}, \ref{thm:block-stationary} and \ref{thm:rank-obstruction} give Theorem~\ref{main:homogeneous}, and Theorems~\ref{thm:one-missed}, \ref{thm:one-missed-involution} and \ref{thm:dihedral-torsion} give the various refinements mentioned in the introduction. By Theorem~\ref{thm:dual-heights}, the existence of some stationary probability at some finite height is equivalent to the virtual abelianness of $\Gamma$, and the measures are then obtained by integrating induced characters, as in \cite{bchi}. What is left open by Proposition~\ref{prop:virtually-cyclic-measure} is the topology of the components, which is the subject of the next section.

\section{Clifford graphs and components}\label{sec:clifford}

We keep the notation of Section~\ref{sec:infinite}, with $\Gamma=P_1*_FP_2$, where $F$ is finite and normal, of index $2$ in both $P_1$ and $P_2$, and we choose elements $s_i\in P_i-F$. Our purpose is to describe the components of the model space, and to see what they can and cannot look like. The answer is governed by the way $s_1,s_2$ permute the irreducible representations of $F$. Conjugation by $s_i$ gives an involution $t_i$ of the set $Irr(F)$ of irreducible representations of $F$, up to equivalence, namely $t_i(\varphi)=\varphi(s_i^{-1}\cdot s_i)$, which does not depend on the choice of $s_i$.

\begin{definition}
The Clifford graph of $\Gamma$ is the graph having as vertices the elements of $Irr(F)$, with an edge of color $i$ between $\varphi$ and $t_i(\varphi)$, whenever $t_i(\varphi)\neq\varphi$.
\end{definition}

Each vertex has at most one edge of each color, so the connected components of the Clifford graph, which are the orbits of the infinite dihedral group generated by $t_1,t_2$, are paths or cycles, with alternating colors. Here an isolated vertex counts as a path, whose 2 ends coincide, and a double edge counts as a cycle of length $2$. At an end of a path, at least one of $t_1,t_2$ fixes the vertex, and we call it the involution fixing that end, choosing one of the 2 if the path is an isolated vertex, and the other one for its second end.

We will use the Clifford theory for subgroups of index $2$, see for instance \cite{cr}. If $t_i(\varphi)=\varphi$, then $\varphi$ extends in exactly 2 ways to $P_i$, the 2 extensions differing by the sign character of $P_i/F$. If $t_i(\varphi)\neq\varphi$, then the induced representation $Ind_F^{P_i}\varphi$ is irreducible, and restricts to $\varphi\oplus t_i(\varphi)$. Every irreducible representation of $P_i$ arises exactly once in this way.

\begin{proposition}\label{prop:clifford-components}
Let $\rho$ be a representation of $\Gamma$ on $\mathbb C^K$, and write $\rho_{|F}=\oplus_\varphi m_\varphi\varphi$. Then $m_\varphi$ is constant on each component of the Clifford graph, and the type of $\rho_{|P_i}$ amounts to the choice, at each vertex fixed by $t_i$, of the multiplicities $a_{i\varphi}$ and $m_\varphi-a_{i\varphi}$ of the 2 extensions of $\varphi$. The component of the model space containing $\rho$ is
\[
 M=U_K\times_{C_F}(C_F/C_1\times C_F/C_2),
\]
where $C_F=\prod_\varphi U_{m_\varphi}$ is the centralizer of $\rho(F)$, acting diagonally, and where $C_F/C_i$ is the product of the Grassmannians $Gr_{a_{i\varphi}}(\mathbb C^{m_\varphi})$ over the vertices fixed by $t_i$, and of the unitary groups $U_{m_\varphi}$ over the edges of color $i$.
\end{proposition}

\begin{proof}
Since $s_i$ conjugates $\rho(F)$ into itself, the multiplicities satisfy $m_{t_i(\varphi)}=m_\varphi$, which gives the first assertion, and the second one follows from the Clifford theory recalled above. By the proof of Proposition~\ref{prop:virtually-cyclic-measure}, the component is the quotient of $U_K\times C_F$ by the relation $(v,h)\sim(vp,p^{-1}hq)$, with $p\in C_1$ and $q\in C_2$, the centralizers of $\rho_{|P_1}$ and $\rho_{|P_2}$. Dividing first by $C_2$ gives $U_K\times_{C_1}(C_F/C_2)$, and since the action of $C_1$ on $C_F/C_2$ extends to $C_F$, the map $[k,y]\to(kC_1,ky)$ identifies $C_F\times_{C_1}(C_F/C_2)$ with $C_F/C_1\times C_F/C_2$, which gives the formula for $M$. Finally, by Clifford theory, $C_i$ is the product of the subgroups $U_{a_{i\varphi}}\times U_{m_\varphi-a_{i\varphi}}\subset U_{m_\varphi}$ at the vertices fixed by $t_i$, and of the diagonal subgroups $U_{m_\varphi}\subset U_{m_\varphi}\times U_{m_\varphi}$ at the edges of color $i$, the 2 multiplicity spaces of an edge being identified by $\rho(s_i)$.
\end{proof}

In particular the real dimension of $M$ is $K^2-\sum_\varphi m_\varphi^2+\dim(C_F/C_1)+\dim(C_F/C_2)$, with $\dim Gr_a(\mathbb C^m)=2a(m-a)$ and $\dim U_m=m^2$. The rational homotopy of $M$ can be computed as well. For a product $H$ of unitary groups, let $f_j(H)$ be the number of its factors $U_n$ with $n\geq j$.

\begin{proposition}\label{prop:clifford-homotopy}
The component $M$ is a connected closed manifold, and for any $j\geq1$ we have
\[
 rank\,\pi_{2j}(M)-rank\,\pi_{2j-1}(M)=f_j(C_1)+f_j(C_2)-f_j(C_F)-\delta_{j\leq K},
\]
where $\delta_{j\leq K}$ is $1$ if $j\leq K$, and $0$ otherwise. In particular these numbers are the same for homeomorphic components.
\end{proposition}

\begin{proof}
The component $M$ is the quotient of $U_K\times C_F$ by the action $(v,h)\cdot(p,q)=(vp,p^{-1}hq)$ of the compact connected group $C_1\times C_2$, which is free, because $vp=v$ forces $p=1$, and then $hq=h$ forces $q=1$. The group $U_n$ has one rational homotopy generator in each of the degrees $1,3,\ldots,2n-1$, and none in even degree. Thus the long exact homotopy sequence of the fibration $C_1\times C_2\to U_K\times C_F\to M$, tensored with $\mathbb Q$, splits into exact sequences $0\to\pi_{2j}(M)\to\pi_{2j-1}(C_1\times C_2)\to\pi_{2j-1}(U_K\times C_F)\to\pi_{2j-1}(M)\to0$, which give the formula.
\end{proof}

For instance, in the proof of Theorem~\ref{thm:dihedral-torsion}, the component on which $T$ has 2 characters, on spaces of dimensions $2$ and $2m-2$, has $C_F=U_2\times U_{2m-2}$, and $C_1=C_2=U_1^2\times U_{m-1}^2$, so the formula gives $4+4-2-1=5$ for $j=1$, while the component on which $T$ is trivial gives $2+2-1-1=2$. These are the ranks of $\pi_2$ found there, both components being simply connected.

We next determine the unitary equivalence classes inside a component. These form the double coset space $C_1\backslash C_F/C_2$, which can be computed component by component on the Clifford graph. The answer involves 2 classical spaces: the relative positions of 2 subspaces of $\mathbb C^m$, described by their principal angles, and the conjugacy classes of $U_m$, described by the eigenvalues.

\begin{theorem}\label{thm:clifford-moduli}
The space of unitary equivalence classes in the component $M$ is a product of factors, one for each component $\omega$ of the Clifford graph with $m_\omega>0$:
\begin{enumerate}
\item If $\omega$ is a path, and $a_L,a_R$ are the multiplicities at its 2 ends, for the involutions fixing them, the factor is $(U_{a_L}\times U_{m_\omega-a_L})\backslash U_{m_\omega}/(U_{a_R}\times U_{m_\omega-a_R})$, the space of relative positions of a pair of subspaces of $\mathbb C^{m_\omega}$, of dimensions $a_L,a_R$.

\item If $\omega$ is a cycle, the factor is the space of conjugacy classes of $U_{m_\omega}$, which is homeomorphic to the symmetric power of order $m_\omega$ of the circle.
\end{enumerate}
In particular, $M$ is a single unitary orbit precisely when no cycle occurs, and every path occurring has an end with multiplicity $0$ or $m_\omega$.
\end{theorem}

\begin{proof}
Write $\mathbb C^K=\oplus_\varphi W_\varphi\otimes V_\varphi$, where $V_\varphi$ carries $\varphi$, and $W_\varphi=\mathbb C^{m_\varphi}$ is its multiplicity space, and fix unitaries $J_{i\varphi}:V_\varphi\to V_{t_i(\varphi)}$ intertwining $\varphi(s_i^{-1}\cdot s_i)$ with $t_i(\varphi)$. Then $\rho(s_i)$ maps $W_\varphi\otimes V_\varphi$ onto $W_{t_i(\varphi)}\otimes V_{t_i(\varphi)}$ as $\sigma_{i\varphi}\otimes J_{i\varphi}$, for a unitary $\sigma_{i\varphi}:W_\varphi\to W_{t_i(\varphi)}$. Since $s_i^2\in F$, at a vertex fixed by $t_i$ the unitary $\sigma_{i\varphi}$ is, after normalization by a scalar, an involution, whose eigenspace for $1$ has dimension $a_{i\varphi}$. At an edge of color $i$, the unitary $\sigma_{i\varphi}$ is arbitrary, and determines $\sigma_{i,t_i(\varphi)}$. The group $C_F=\prod_\varphi U(W_\varphi)$ acts on these data by $\sigma_{i\varphi}\to g_{t_i(\varphi)}\sigma_{i\varphi}g_\varphi^{-1}$, and the equivalence classes of representations in $M$ are the orbits of this action. Everything splits over the components of the Clifford graph, so we can assume that there is only one, $\omega$, and write $m=m_\omega$.

If $\omega$ is a path, we can use the gauge freedom at all vertices but one, in order to make all the unitaries attached to the edges equal to $1$, which identifies all the spaces $W_\varphi$ with a single $W=\mathbb C^m$. The remaining data are the 2 involutions at the ends, considered up to simultaneous conjugation by $U(W)$, that is, a pair of subspaces of dimensions $a_L,a_R$, up to unitaries. If $\omega$ is a cycle, of length $k$, we can do the same along the path obtained by removing one edge, and the unitary $z$ attached to that edge then remains, modulo the residual simultaneous conjugation, which gives the space of conjugacy classes of $U_m$.

The relative position of 2 subspaces of dimensions $a,b$ of $\mathbb C^m$ is described by $\min(a,m-a,b,m-b)$ principal angles, which is $0$ precisely when one of the subspaces is $0$ or $\mathbb C^m$, and the space of conjugacy classes of $U_m$ is never a point, for $m\geq1$. This gives the last assertion.
\end{proof}

For the infinite dihedral group itself, $F$ is trivial, the Clifford graph is a single vertex, and Theorem~\ref{thm:clifford-moduli} recovers the angles between the 2 Grassmannian points, already seen in Section~\ref{sec:free}. The equivalence classes are relevant to stationarity, through the following simple observation.

\begin{corollary}\label{cor:clifford-atoms}
If the model space is homogeneous, with stationary invariant probability, then for each of its components, the factors of Theorem~\ref{thm:clifford-moduli} are all different from points.
\end{corollary}

\begin{proof}
Let $\langle u\rangle$ be an infinite cyclic normal subgroup of finite index, as in Proposition~\ref{prop:virtually-cyclic-measure}, and let $\omega$ be a component of the Clifford graph with $m_\omega>0$. The sum $E_\omega$ of the isotypic components of $\rho_{|F}$ over the vertices of $\omega$ is invariant under $\Gamma$. If the factor attached to $\omega$ is a point, the restriction of $\rho$ to $E_\omega$ has the same unitary type at all points of the component, and so $\rho(u)$ has, on $E_\omega$, the same eigenvalues at all points of the component. Since the component has mass $1/s$ under the invariant probability, the expected eigenvalue distribution of $\rho(u)$ then has atoms. But for a stationary probability this distribution is the Haar measure of the circle, as in the proof of Proposition~\ref{prop:virtually-cyclic-measure}, a contradiction.
\end{proof}

When $F$ acts by scalars, this leads to a complete answer. Observe that if $\rho(F)$ consists of scalars, given by a linear character $\varphi$, then $t_1,t_2$ fix $\varphi$, and the component of $\rho$ is simply $Gr_{a_1}(\mathbb C^K)\times Gr_{a_2}(\mathbb C^K)$, with $a_i=a_{i\varphi}$, because $C_F=U_K$.

\begin{theorem}\label{thm:scalar-type}
Assume that $F$ acts by scalars at all points of the model space $X$. Then $X$ is homogeneous, with stationary invariant probability, precisely when $F$ is central, and the components of $X$ are the spaces $X_\varphi$, with $\varphi$ running over the characters of $F$, consisting of the points on which $F$ acts by $\varphi$, and both $s_1,s_2$ have trace $0$. In this case $X\simeq\widehat F\times Gr_{K/2}(\mathbb C^K)^2$.
\end{theorem}

\begin{proof}
Write $u=f(s_2s_1)^k$, with $f\in F$ and $k\neq0$, and let $\rho$ be in a component $Gr_{a_1}(\mathbb C^K)\times Gr_{a_2}(\mathbb C^K)$, with $F$ acting by $\varphi$. Then $\rho(s_i)=w_iR_i$, with $w_i$ a fixed scalar, and $R_i$ an involution whose eigenspace $A_i$ for $1$ has dimension $a_i$, and so $\rho(u)$ is a scalar multiple of $(R_2R_1)^k$. Now $R_2R_1$ is the identity on $(A_1\cap A_2)\oplus(A_1^\perp\cap A_2^\perp)$, and is $-1$ on $(A_1\cap A_2^\perp)\oplus(A_1^\perp\cap A_2)$, and these spaces have dimensions at least $|a_1+a_2-K|$ and $|a_1-a_2|$. Thus, as in the proof of Corollary~\ref{cor:clifford-atoms}, stationarity forces $a_1=a_2=K/2$, which means that $s_1,s_2$ have trace $0$. All components are then homeomorphic, and condition (1) in Proposition~\ref{prop:virtually-cyclic-measure} states that the sum of the characters $\varphi$ labelling the components is a multiple of the regular representation of $F$. This happens precisely when $F$ is abelian, and each of its characters labels exactly one component. Since $t_1,t_2$ fix all the characters, $s_1,s_2$ then commute with $F$, so $F$ is central.

Conversely, under these conditions $U_K\times U_K$ acts transitively on each component, and together with the permutations of the components, we obtain a transitive compact group action on $X$. Condition (1) of Proposition~\ref{prop:virtually-cyclic-measure} holds, and so does condition (2), because the generic eigenvalues of $R_2R_1$ are of the form $e^{\pm i\theta}$, with $\theta$ varying, and Proposition~\ref{prop:virtually-cyclic-measure} gives the stationary invariant probability.
\end{proof}

For $F=T$ of exponent $2$ at height one, this is the case (2) of Theorem~\ref{thm:dihedral-torsion}. Thus, when $F$ acts by scalars, the Clifford graph analysis gives a complete answer to the homogeneity question, with the model space being a disjoint union of products of 2 Grassmannians.

\section{Euler characteristic obstructions}\label{sec:euler}

Beyond the scalar case of Theorem~\ref{thm:scalar-type}, the components can fail to be homogeneous, even when they are unique, and even though stationary probabilities exist. In this section we prove this, first at height one by using the rational cohomology ring, and then at all heights by using the top power map on $H^2$, which leads as well to a classification result. Here is the simplest example. Consider $\Gamma=\mathbb Z_2\times D_\infty$, with $\mathbb Z_2=\langle f\rangle$ and $D_\infty=\langle s_1,s_2\rangle$, and the faithful action of its dual given by the 2 Klein subgroups $P_1=\langle f,s_1\rangle$ and $P_2=\langle f,s_2\rangle$, on $4+4$ points. Here $d=4$, and at height one a balanced representation on $\mathbb C^4$ consists of an involution $f$ with 2 eigenspaces $E,E^\perp$ of dimension $2$, together with 2 involutions $s_1,s_2$ commuting with $f$, each of them having on $E$ and on $E^\perp$ 2 eigenspaces of dimension one.

\begin{theorem}\label{thm:klein-flags}
For the above action of the dual of $\mathbb Z_2\times D_\infty$, the model space at height one is a connected, simply connected closed manifold of dimension $16$, which carries a stationary probability, but on which no compact group acts transitively. In fact, its rational cohomology ring is not that of a simply connected homogeneous space of a compact Lie group.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:clifford-components}, with $C_F=U_2\times U_2$ and $C_1=C_2=U_1^4$, the model space $M$ is connected, and consists of the data $(E,A,B,A',B')$, where $E\in Gr_2(\mathbb C^4)$, and $A,B\subset E$ and $A',B'\subset E^\perp$ are lines, the eigenlines of $s_1,s_2$ for the eigenvalue $1$. The data $(E,A,A')$ amount to the ordered orthogonal decomposition $A\oplus(E\ominus A)\oplus A'\oplus(E^\perp\ominus A')$, that is, to a point of the flag manifold $Fl_4=U_4/U_1^4$, and so $M$ is the fiber product over $Fl_4$ of the projective bundles $P(L_1\oplus L_2)$ and $P(L_3\oplus L_4)$, where $L_1,\ldots,L_4$ are the tautological line bundles. With $x_i=c_1(L_i)$, the Leray--Hirsch theorem gives the following presentation, with $z,z'$ of degree $2$:
\[
 H^*(M,\mathbb Q)=\mathbb Q[x_1,x_2,x_3,x_4,z,z']/(e_1,e_2,e_3,e_4,(z-x_1)(z-x_2),(z'-x_3)(z'-x_4)).
\]
Here $e_1,\ldots,e_4$ are the elementary symmetric functions of $x_1,\ldots,x_4$. Thus $H^*(M,\mathbb Q)$ is free over $H^*(Fl_4,\mathbb Q)$ with basis $1,z,z',zz'$, its Poincar\'e polynomial in $q=t^2$ is $[4]_q[3]_q[2]_q^3$, and its Euler characteristic is $96$. The base $Fl_4$ and the fiber $P^1(\mathbb C)\times P^1(\mathbb C)$ are simply connected, so $M$ is simply connected as well.

We claim that no nonzero $l\in H^2(M,\mathbb Q)$ satisfies $l^2=0$. Write $l=\alpha+\beta z+\gamma z'$, with $\alpha\in H^2(Fl_4,\mathbb Q)$ and $\beta,\gamma\in\mathbb Q$. Using $z^2=(x_1+x_2)z-x_1x_2$ and $z'^2=(x_3+x_4)z'-x_3x_4$, the coefficient of $zz'$ in $l^2$ is $2\beta\gamma$, and the coefficient of $z$ is $\beta(2\alpha+\beta(x_1+x_2))$. If $\beta\neq0$, we obtain $\gamma=0$ and $\alpha=-\beta(x_1+x_2)/2$, and then the component of $l^2$ in $H^4(Fl_4,\mathbb Q)$ is as follows:
\[
 \alpha^2-\beta^2x_1x_2=\frac{\beta^2}{4}(x_1-x_2)^2.
\]
This is nonzero, because modulo $e_1$ the quadratic form $e_2$ has rank $3$, while $(x_1-x_2)^2$ has rank one, so $(x_1-x_2)^2$ is not in the ideal. The case $\gamma\neq0$ is similar, and if $\beta=\gamma=0$, then $l^2=\alpha^2$, which vanishes only for $\alpha=0$, by the same rank argument.

Suppose that a compact group acts transitively on $M$. Its quotient by the kernel acts faithfully and transitively on the connected finite dimensional manifold $M$, so this quotient is a compact Lie group by Montgomery and Zippin \cite{mz}. It suffices, then, to rule out any simply connected homogeneous space $G/H$ of a compact Lie group having the rational cohomology ring of $M$.

The identity component of $G$ is transitive, since its orbits are open and $G/H$ is connected. We may thus take $G$ connected, and simple connectivity of $G/H$ gives connectedness of $H$ by the homotopy sequence. Since $\chi(G/H)=96$, Hopf and Samelson \cite{hs} give equal ranks. A common maximal torus $T\subset H$ contains the connected center $Z(G)^0$. We quotient by $Z(G)^0$ and lift the resulting semisimple group to its simply connected cover $G_1\times\cdots\times G_r$. The lifted stabilizer is again connected and contains the product maximal torus. Each of its root spaces belongs to a single simple factor, so its Lie algebra splits by factors. Hence the stabilizer is $\prod_i H_i$ and $G/H$ is the product of the $G_i/H_i$, with $H_i$ connected of maximal rank. We omit point factors.

For each remaining factor, let $h$ be the Coxeter number of $G_i$. Every invariant degree of $H_i$ is strictly less than $h$. To see this in the maximal rank setting of Borel and de Siebenthal \cite{bds}, choose positive roots for $G_i$ and restrict them to $H_i$. If $\Psi$ is a simple component of the roots of $H_i$, write its highest root as $\theta_\Psi=\sum_j m_j\beta_j$ in its simple roots. Each $m_j$ is positive. Taking heights in the ambient positive system gives
\[
 h_\Psi-1=\sum_j m_j\ \leq\ {\rm ht}(\theta_\Psi)\ \leq\ h-1 .
\]
Equality throughout would make each $\beta_j$ an ambient simple root and $\theta_\Psi$ the ambient highest root. The latter uses every ambient simple root, so $\Psi$ would be the whole root system and $H_i=G_i$. Thus $h_\Psi<h$. The largest invariant degree of $\Psi$ is $h_\Psi$, and torus directions have degree $1$, proving the bound.

By Borel \cite{bor}, the Poincar\'e polynomial of $G_i/H_i$ is the product of $[d]_q$ over the invariant degrees of $G_i$, divided by the corresponding product for $H_i$. Since $h$ is the largest degree of $G_i$, the cyclotomic factor $\Phi_h$ occurs in the numerator and survives in the quotient. The product over all $i$ is
\[
 [4]_q[3]_q[2]_q^3=\Phi_2^4\Phi_3\Phi_4 .
\]
Thus $h\in\{2,3,4\}$, and the possible types are $A_1,A_2,A_3$ and $B_2=C_2$. At most one $A_2$ factor occurs, since each contributes $\Phi_3$. At most one factor of type $A_3$ or $B_2$ occurs in total, since each contributes $\Phi_4$. The degrees of $A_2$ are $2,3$, so its numerator contributes one copy of $\Phi_2$. The degrees of $A_3$ and $B_2$ are $2,3,4$ and $2,4$, respectively, so either numerator contributes 2 copies. This accounts for at most three copies of $\Phi_2$. The fourth forces an $A_1$ factor, whose proper connected maximal rank stabilizer is a maximal torus. Thus $G/H$ has a factor $SU_2/\mathbb T=P^1(\mathbb C)$. Pulling back its degree-$2$ generator gives a nonzero class with square zero, contradicting the ring computation for $M$.

Finally, $\Lambda=\langle s_2s_1\rangle$ is a normal infinite cyclic subgroup of index $4$, meeting $P_1,P_2$ trivially. Each $P_i$ acts freely and transitively on the 4 cosets of $\Lambda$, so $Ind_\Lambda^\Gamma\chi$ restricts to the regular representation of each $P_i$ and gives a point at height one. Its normalized character vanishes off $\Lambda$, and on $\Lambda$ it is the average of 4 conjugates of $\chi$. Integrating over $\widehat\Lambda$ with Haar probability gives the group trace, hence a stationary probability on $M$.
\end{proof}

At height one, this cohomological statement is stronger than the one at all heights given below, which only excludes the homogeneous spaces of positive Euler characteristic. We now give this second obstruction, which works at every height. For an oriented closed manifold $Y$ of real dimension $2n$, consider the top power on $H^2(Y,\mathbb R)$, that is, the homogeneous polynomial $v\to\int_Y v^n$. We first record how this polynomial behaves on a homogeneous space and under projection to a smaller flag manifold or bundle.

\begin{lemma}\label{lem:top-split}
For a connected oriented compact homogeneous space of positive Euler characteristic, the top power on $H^2$ is zero or a product of real linear forms, up to a constant. Suppose that $p:M\to N$ is a bundle of closed oriented manifolds with connected base and oriented fibers of real dimension $2f$. Assume that a class $\eta\in H^2(M,\mathbb R)$ has nonzero $\int_{p^{-1}(x)}\eta^f$. If the top power of $M$ splits into real linear factors and the top power of $N$ is nonzero, then the latter splits as well.
\end{lemma}

\begin{proof}
For the first assertion we use a connected compact Lie presentation $G/H$, as in Theorem~\ref{thm:klein-flags}, and a maximal torus $T$ of $G$ contained in $H$. Choose closed representatives linearly on $H^2$ and average over $G$. This preserves their cohomology classes since $G$ is connected. At the base point the tangent representation of $T$ splits into real root planes indexed by distinct pairs of opposite roots. There are no trivial weights, and the planes are pairwise inequivalent. A $G$-invariant $2$-form is therefore a scalar multiple of the area form on each plane, with no cross terms. Each scalar is linear in the class. The top exterior power is their product times a fixed volume form, and transitivity gives the assertion after integration. This argument also applies if $M$ is only homeomorphic to such a quotient, since the top power is defined in cohomology.

For the bundle assertion put $\dim_{\mathbb R}N=2n$. In the polynomial $\int_M(p^*v+z\eta)^{n+f}$, the first nonzero coefficient in $z$ is
\[
 \binom{n+f}{f}\left(\int_{p^{-1}(x)}\eta^f\right)\left(\int_N v^n\right)
\]
at degree $f$, by integration along the fibers. If the polynomial is a product of linear forms in $(v,z)$, exactly $f$ factors are multiples of $z$. Restricting the remaining factors to $z=0$ gives the asserted factorization.
\end{proof}

Consider the manifold $N$ of triples $(E,A,B)$, with $E\subset\mathbb C^{2a+b}$ of dimension $2a$ and $A,B\subset E$ of dimension $a$. The 2 subspaces in $E$ can vary independently. For a varying subspace $V$ write $h_V=c_1(\det V^*)$.

\begin{proposition}\label{prop:incidence-pencil}
Assume that $a\geq1$ and that $b>0$ is even. Put $n=2ab+2a^2$. The polynomial $P(t)=\int_N((t-1)h_E+h_A+h_B)^n$ is strictly positive for every real $t$ and has degree $2ab$. In particular the top power on $H^2(N,\mathbb R)$ does not split into real linear factors.
\end{proposition}

\begin{proof}
Represent $h_V$ by the Grassmannian form induced by the Pl\"ucker embedding. At $V$ it is the imaginary part of $Tr(X^*Y)$ on $Hom(V,V^\perp)$, up to the same positive constant for all 3 Grassmannians, as follows by differentiating the determinant metric. We use the complex orientation. At $(E,A,B)$ split the tangent space into the horizontal space $Hom(E,E^\perp)$ and the 2 vertical spaces $Hom(A,E\ominus A)$ and $Hom(B,E\ominus B)$. In the ambient Grassmannian of $A$, a horizontal vector $X$ induces $X_{|A}$ with image in $E^\perp$, orthogonal to the image of the vertical variation. The same holds for $B$. Thus the form representing the class in the integral is the standard positive form on the 2 vertical spaces, with no mixed terms. Its horizontal Hermitian form is given by the operator on $E$
\[
 D_t=(t-1)1_E+P_A+P_B,
\]
where $P_A,P_B$ are orthogonal projections. Indeed its value on $X$ is proportional to $Tr(D_tX^*X)$. Taking the determinant on $Hom(E,E^\perp)$ gives $\det(D_t)^b$, since $\dim E^\perp=b$. The top power is therefore $\det(D_t)^b$ times a positive volume form independent of $t$.

This density is everywhere $\geq0$. If $t\ne0$, take $B=E\ominus A$, so that $D_t=t1_E$. For $t=0$ take $B=A$, so that $D_0=2P_A-1_E$ is invertible. For each $t$ the density is thus positive on an open set. Its leading coefficient is positive as well, since $\det(D_t)$ is monic of degree $2a$. This proves both assertions about $P$. A product of real linear forms restricted to this affine line would be constant or would have a real zero.
\end{proof}

For the Klein subgroup example at height $m$, the relevant parameters are $a=m$, $b=2m$. As a check, the program \texttt{incidence\_volumes.py} computes the integral independently by the localization formula of Atiyah and Bott \cite{ab}, summing over coordinate flags for a diagonal circle. At height one it gives a positive multiple of $3t^4-3t^2+1$. At height $2$ the polynomial has degree $16$, and the exact Sturm count again gives no real zeros.

\begin{theorem}\label{thm:positive-euler}
Let $\Gamma$ have finite normal subgroup $F$ with $\Gamma/F=D_\infty$, and fix an admissible height. Suppose that the model space $X$ has a component of nonzero Euler characteristic. Then $X$ is homogeneous with stationary invariant probability precisely in the scalar cases of Theorem~\ref{thm:scalar-type}. This characterizes all such models when $F$ is central.
\end{theorem}

\begin{proof}
Suppose that $X$ is homogeneous with stationary invariant probability. Its components are homeomorphic, so they all have nonzero Euler characteristic. In Proposition~\ref{prop:clifford-components} each component fibers over $U_K/C_F$. Multiplicativity of the Euler characteristic and the equal rank criterion imply
\[
 K=rank\,C_F=\sum_\varphi m_\varphi,\qquad K=\sum_\varphi m_\varphi\dim\varphi.
\]
Thus every occurring $\varphi$ is linear. An edge carrying positive multiplicity would contribute a unitary group to the fiber, of Euler characteristic zero. All occurring characters are therefore fixed by both involutions. By Proposition~\ref{prop:virtually-cyclic-measure}(1), their sum with multiplicities across components contains every irreducible of $F$. Thus $F$ is abelian, and $s_1,s_2$ fix all its characters under conjugation. Since characters separate points, $F$ is central in $\Gamma$.

Fix a component. The $F$-eigenspaces $E_j$ give an ordered orthogonal decomposition of $\mathbb C^K$. On $E_j$ the 2 generators are scalar multiples of involutions. Let $A_j,B_j\subset E_j$ be their positive eigenspaces after this normalization. The argument in Theorem~\ref{thm:scalar-type} applies separately on each $E_j$. Indeed, if the 2 ranks are unequal or do not sum to $\dim E_j$, the product of the involutions has a fixed eigenvalue $1$ or $-1$ on this summand at every point. An infinite-order lift $s_2s_1$ of a translation then has an eigenvalue fixed on the component. This gives an atom of positive mass in its averaged eigenvalue distribution, whereas stationarity makes that distribution Haar on the circle. Hence $\dim E_j=2a_j$ and $\dim A_j=\dim B_j=a_j$ for every $j$.

Suppose that there are at least 2 eigenspaces. Forget all but $(E_1,A_1,B_1)$. This gives a bundle over the manifold $N$ of Proposition~\ref{prop:incidence-pencil} with $a=a_1$ and $b=\sum_{j>1}2a_j>0$. There is a class $\eta$ as in Lemma~\ref{lem:top-split}. To see this, order the eigenspaces starting with $E_1$ and identify each later one with the successive quotient in the resulting partial flag. The full component is then a product of relative Grassmannians over this flag manifold, with 2 choices in each tautological quotient. This identifies it smoothly with a projective variety, and the forgetful map is algebraic in these coordinates. A hyperplane class of a projective embedding restricts to a class of positive top integral on every fiber. In particular the full component has nonzero top power. Homogeneity and the lemma would force the top power on $N$ to split, contrary to the proposition. Thus only one eigenspace occurs on each component. Theorem~\ref{thm:scalar-type} now gives the claimed classification and its converse. Finally, if $F$ is central, every component is already a bundle of products of Grassmannians over a partial flag manifold, so all have positive Euler characteristic.
\end{proof}

This gives the following conclusion at all heights for the action in Theorem~\ref{thm:klein-flags}, which is Theorem~\ref{main:klein} from the introduction.

\begin{theorem}\label{cor:klein-all}
For the $2$ Klein subgroups of $\mathbb Z_2\times D_\infty$, the model space at each height $m\geq1$ is a simply connected closed manifold of real dimension $16m^2$. It carries a stationary probability, and no compact group acts transitively on it.
\end{theorem}

\begin{proof}
Balance on either Klein subgroup gives 2 eigenspaces $E,E^\perp$ of dimension $2m$ for the central involution, and requires an $m$-plane for each reflection on each eigenspace. These are all the data. Thus the base is $Gr_{2m}(\mathbb C^{4m})$ and the fiber is $Gr_m(\mathbb C^{2m})^4$. Both are simply connected, and their real dimensions are $8m^2$ each. Taking $m$ copies of the height-one representation transports its stationary probability to height $m$, since it preserves normalized traces. To exclude even a transitive action without the measure condition, forget the 2 planes in $E^\perp$. The same hyperplane class as in the theorem applies, and Proposition~\ref{prop:incidence-pencil} with $a=m$, $b=2m$ contradicts Lemma~\ref{lem:top-split}.
\end{proof}

By multiplicativity, the Euler characteristic of this model space is $\binom{4m}{2m}\binom{2m}{m}^4$, which is $96$ at height one, in agreement with the computation in the proof of Theorem~\ref{thm:klein-flags}, and grows like $4096^m$, up to a polynomial factor. In particular these spaces are far from being single orbits, and the obstruction is genuinely topological.

The remaining question concerns components of Euler characteristic zero. In fact, if all orbit subgroups meet $F$ trivially, each nontrivial orbit subgroup maps isomorphically to a reflection subgroup of $D_\infty$. The sum of the trivial and sign characters of $D_\infty$ is regular on every reflection subgroup. Taking $K/2$ copies and pulling back to $\Gamma$ gives a model point with $F$ trivial. Its component is $Gr_{K/2}(\mathbb C^K)^2$ and has positive Euler characteristic, so Theorem~\ref{thm:positive-euler} applies.

\begin{question}\label{qu:homogeneous-duals}
Let $\Gamma$ have noncentral finite normal subgroup $F$ with infinite dihedral quotient. Can the model space be homogeneous with stationary invariant probability when every component has Euler characteristic zero and some orbit subgroup meets $F$ nontrivially?
\end{question}

The example $\Gamma=S_3*_{\mathbb Z_3}S_3$ remains open. Take as orbit subgroups the cyclic groups generated by an element $r$ of order $3$ and by the 2 reflections $s_1,s_2$, respectively. The Clifford graph has a vertex fixed by both involutions, the trivial character, and a double edge $\{\omega,\bar\omega\}$. At height $m$ the balance conditions force $m_\varphi=2m$ for all 3 characters and $a_{i1}=m$, giving a single component. By Theorem~\ref{thm:clifford-moduli} its equivalence classes are parametrized by $m$ principal angles and the conjugacy classes of $U_{2m}$. At height one the component has dimension $36$ and Euler characteristic zero.

In this example only homogeneity remains to be decided, at every height. Indeed $\Lambda=\langle s_2s_1\rangle$ is normal of index $6$, since $s_2s_1$ centralizes $\mathbb Z_3$ and both reflections invert it. For $\chi\in\widehat\Lambda$ with $\chi(s_2s_1)\notin\{1,-1\}$, the induced representation $Ind_\Lambda^\Gamma\chi$ is regular on each orbit subgroup up to multiplicity, by the free action on the cosets of $\Lambda$. The translation has eigenvalues $\chi(s_2s_1)^{\pm1}$. Taking $m$ copies gives condition (2) of Proposition~\ref{prop:virtually-cyclic-measure}, and condition (1) follows from the equal multiplicities on $\mathbb Z_3$. Thus a transitive compact action on this component would already imply the existence of one with stationary invariant probability.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}
\setlength{\parskip}{0pt}
\phantomsection\addcontentsline{toc}{section}{References}

\bibitem{al} S.A. Amitsur and J. Levitzki, Minimal identities for algebras, {\em Proc. Amer. Math. Soc.} {\bf 1} (1950), 449--463.

\bibitem{ab} M.F. Atiyah and R. Bott, The moment map and equivariant cohomology, {\em Topology} {\bf 23} (1984), 1--28.

\bibitem{bbi} T. Banica and J. Bichon, Hopf images and inner faithful representations, {\em Glasg. Math. J.} {\bf 52} (2010), 677--703.

\bibitem{bchi} T. Banica and A. Chirvasitu, Thoma type results for discrete quantum groups, {\em Internat. J. Math.} {\bf 28} (2017), 1750103.

\bibitem{qflat} T. Banica and A. Chirvasitu, Quasi-flat representations of uniform groups and quantum groups, {\em J. Algebra Appl.} {\bf 18} (2019), 1950155.

\bibitem{bf} T. Banica and A. Freslon, Modelling questions for quantum permutations, {\em Infin. Dimens. Anal. Quantum Probab. Relat. Top.} {\bf 21} (2018), 1--26.

\bibitem{bne} T. Banica and I. Nechita, Flat matrix models for quantum permutation groups, {\em Adv. in Appl. Math.} {\bf 83} (2017), 24--46.

\bibitem{bgp} T. Banica and GPT 6.2, The modeling conjecture for quantum permutation groups, \mbox{zenodo:24744939} (2026).

\bibitem{bich} J. Bichon, Algebraic quantum permutation groups, {\em Asian-Eur. J. Math.} {\bf 1} (2008), 1--13.

\bibitem{bcr} J. Bochnak, M. Coste and M.F. Roy, Real algebraic geometry, Springer (1998).

\bibitem{bor} A. Borel, Sur la cohomologie des espaces fibr\'es principaux et des espaces homog\`enes de groupes de Lie compacts, {\em Ann. of Math.} {\bf 57} (1953), 115--207.

\bibitem{bds} A. Borel and J. de Siebenthal, Les sous-groupes ferm\'es de rang maximum des groupes de Lie clos, {\em Comment. Math. Helv.} {\bf 23} (1949), 200--221.

\bibitem{bcf} M. Brannan, A. Chirvasitu and A. Freslon, Topological generation and matrix models for quantum reflection groups, {\em Adv. Math.} {\bf 363} (2020), 1--56.

\bibitem{cr} C.W. Curtis and I. Reiner, Methods of representation theory I, Wiley (1981).

\bibitem{dek} Th.J. Dekker, On free products of cyclic rotation groups, {\em Canad. J. Math.} {\bf 11} (1959), 67--69.

\bibitem{et} P. Etingof, Lie groups and Lie algebras I and II, \href{https://ocw.mit.edu/courses/18-755-lie-groups-and-lie-algebras-ii-spring-2024/}{MIT OpenCourseWare} (2024).

\bibitem{fathi} A. Fathi, Structure of the group of homeomorphisms preserving a good measure on a compact manifold, {\em Ann. Sci. \'Ecole Norm. Sup.} {\bf 13} (1980), 45--93.

\bibitem{hatch} A. Hatcher, Algebraic topology, Cambridge University Press (2002).

\bibitem{hs} H. Hopf and H. Samelson, Ein Satz \"uber die Wirkungsr\"aume geschlossener Liescher Gruppen, {\em Comment. Math. Helv.} {\bf 13} (1941), 240--251.

\bibitem{mal} A. Malcev, On isomorphic matrix representations of infinite groups, {\em Mat. Sb.} {\bf 8} (1940), 405--422.

\bibitem{mas} B. Maskit, Kleinian groups, Springer (1988).

\bibitem{mz} D. Montgomery and L. Zippin, Topological transformation groups, Interscience (1955).

\bibitem{ota} Opus 5.5 and Teo 2.0, Flat linearity of uniform groups, \mbox{zenodo:24229311} (2026).

\bibitem{ramras} D.A. Ramras, Periodicity in the stable representation theory of crystallographic groups, {\em Forum Math.} {\bf 26} (2014), 177--219.

\bibitem{shalen} P.B. Shalen, Linear representations of certain amalgamated products, {\em J. Pure Appl. Algebra} {\bf 15} (1979), 187--197.

\bibitem{thoma} E. Thoma, \"Uber unit\"are Darstellungen abz\"ahlbarer, diskreter Gruppen, {\em Math. Ann.} {\bf 153} (1964), 111--138.

\bibitem{wa1} S. Wang, Free products of compact quantum groups, {\em Comm. Math. Phys.} {\bf 167} (1995), 671--692.

\bibitem{wa2} S. Wang, Quantum symmetry groups of finite spaces, {\em Comm. Math. Phys.} {\bf 195} (1998), 195--211.

\bibitem{wo1} S.L. Woronowicz, Compact matrix pseudogroups, {\em Comm. Math. Phys.} {\bf 111} (1987), 613--665.

\bibitem{wo2} S.L. Woronowicz, Tannaka-Krein duality for compact matrix pseudogroups. Twisted SU(N) groups, {\em Invent. Math.} {\bf 93} (1988), 35--76.

\end{thebibliography}
\end{document}